\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={Sai Vemprala},pdftitle={Spacetime cannot be continued back through a vacuum Kasner-like Big Bang}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Mt}{\widetilde{M}}
\newcommand{\gt}{\tilde{g}}
\newcommand{\kt}{\tilde{k}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cC}{\mathcal{C}}
\newcommand{\cA}{\mathcal{A}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\cZ}{\mathcal{U}}
\newcommand{\fA}{\mathsf{A}}
\newcommand{\fL}{\mathsf{L}}
\newcommand{\BB}{\mathbb{B}}
\newcommand{\Riem}{\mathbf{R}}
\newcommand{\vp}{\varpi}
\newcommand{\obs}{\mathrm{obs}}
\newcommand{\nf}{\mathsf{n}}
\newcommand{\xb}{\bar\xi}
\newcommand{\ub}{\bar u}
\newcommand{\Pb}{\bar\Pi}
\newcommand{\Wb}{\overline{W}}
\newcommand{\Hb}{\overline{H}}
\newcommand{\vb}{\bar v}
\newcommand{\tp}{\mathsf{T}}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\diag}{diag}
\title{Spacetime cannot be continued back through a vacuum Kasner-like Big Bang}
\author{Sai Vemprala}
\date{1 January 2027 (draft)}

\begin{document}
\maketitle

\begin{abstract}
Spacetime cannot be continued back through a vacuum Kasner-like Big Bang. If the limiting exponents add up to at least $1$ at every point, as they do in vacuum and with a scalar field, no continuous Lorentzian extension has a past boundary point reached by a timelike curve. In general, a timelike curve can emerge from a point of a Kasner-like Big Bang only in the exceptional case where all but one of the exponents there vanish and the remaining one lies in $[0,1)$.

We allow compact spatial slices and their covers, in any dimension, with no symmetry or field equation. The exponents are continuous, may vary in space and must be less than $1$. For exact power-law metrics on a torus with constant exponents in this range, a continuous past extension exists exactly in the exceptional case. If all exponents are also at least $-1$, the other exact models on the full time interval $(0,\infty)$ admit no continuous extension in either direction.

Applications include the Schwarzschild singularity and, from the estimates stated in the sources, stable Big Bang formation in the sub-critical regime under our regularity hypotheses and with final exponents below $1$. These include polarised $U(1)$ vacuum solutions in $3+1$ dimensions and vacuum solutions without symmetry in high dimensions. The limiting scalar velocity may vanish. The proof compares time separations in small diamonds. This forces the transverse tidal curvature to vanish along a limiting geodesic. For a light ray along expanding directions, comparing two consecutive time intervals gives the remaining contradiction.

AI systems found and refereed a first proof. One further independent AI referee read the rewritten proof printed here, and we incorporated its findings. No human expert has read the proof. A Lean formalisation is in progress. Nothing in this version is machine-checked.
\end{abstract}

\section{Introduction}

\subsection{The result}

The model of an anisotropic big-bang singularity is the Kasner-type metric $-\dd t^2+\sum_it^{2p_i}(\dd x^i)^2$ with exponents $p_1,\dots,p_n$: proper lengths in the direction $x^i$ behave like $t^{p_i}$, so a direction with a positive exponent collapses towards $t=0$ and a direction with a negative exponent expands. In \cite{P3} we introduced a class of spacetimes without symmetry whose singularity is of this kind at every point, with exponents that vary from point to point, and proved that no continuous Lorentzian metric continues such a spacetime to the past when the limiting model has positive Ricci curvature in every null direction. Vacuum singularities, for which the model is Ricci flat, were out of reach of that method. Here we remove the condition. What remains is a condition on the signs of the exponents at the point of the singularity under consideration, and for exact models it cannot be weakened (Theorem~\ref{thm:exact}).

We recall the class \cite[Definition~1.1]{P3}.

\begin{definition}\label{def:class}
Let $n\ge1$ be an integer. A \emph{Kasner-like big bang} consists of the following data.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item A compact connected smooth $n$-manifold $N$ without boundary and a number $t_1\in(0,\infty]$.
\item On $M=(0,t_1)\times N$ a Lorentzian metric
\[
g=-\alpha^2\,\dd t^2+h_t ,
\]
where $\alpha:M\to(0,\infty)$, each $h_t$ is a Riemannian metric on $N$, and $\alpha$ and the components of $h_t$ in local coordinates of $N$ are functions of class $C^3$ of $(t,x)$. We write $e_0=\alpha^{-1}\partial_t$ and $\nabla$ for the Levi-Civita connection of $g$.
\item A finite open cover $U_1,\dots,U_r$ of $N$ and, for each $a$, vector fields $e_1,\dots,e_n$ of class $C^2$ on $(0,t_1)\times U_a$ that are tangent to the slices $\{t\}\times N$, orthonormal for $g$, and Fermi--Walker transported along $e_0$:
\[
g(\nabla_{e_0}e_I,e_J)=0\qquad(1\le I,J\le n).
\]
We write
\[
k_{IJ}=g(\nabla_{e_I}e_0,e_J),\qquad\gamma_{IJK}=g(\nabla_{e_I}e_J,e_K)
\]
for the components of the second fundamental form of the slices and for the spatial connection coefficients in this frame.
\item A number $t_0\in(0,t_1)$, a function $\vp:(0,t_0]\to[0,\infty)$ with $\vp(t)\to0$ as $t\to0$, and for each $a$ a continuous map $\kappa=(\kappa_{IJ})$ from $U_a$ to the symmetric $n\times n$ matrices, such that on $(0,t_0]\times U_a$, for all indices $I,J,K,L\in\{1,\dots,n\}$,
\begin{align}
|\alpha-1|+t\,|e_I\alpha|+t^2\,|e_Ie_J\alpha|&\le\vp(t),\label{eq:lapse}\\
|t\,k_{IJ}-\kappa_{IJ}|+t\,|e_L(t\,k_{IJ})|+|t\,\partial_t(t\,k_{IJ})|&\le\vp(t),\label{eq:k}\\
t\,|\gamma_{IJK}|+t^2\,|e_L\gamma_{IJK}|&\le\vp(t).\label{eq:gamma}
\end{align}
Here $\kappa_{IJ}$ is evaluated at $x$ and everything else at $(t,x)$.
\item For every $a$ and every $x\in U_a$, every eigenvalue of the matrix $\kappa(x)$ is less than $1$.
\end{enumerate}
Its \emph{spacetime} is $(M,g)$, time-oriented by $\partial_t$.
\end{definition}

With the sign used here, $\partial_th_t=2\alpha k$. On the overlap of two patches the two matrices $\kappa(x)$ are conjugate by an orthogonal matrix \cite[Lemma~3.2]{P3}, and their common eigenvalues
\[
p_1(x)\le\dots\le p_n(x)<1
\]
are the \emph{Kasner exponents} at $x$; they are continuous functions on $N$. We write $\T^n=\R^n/(2\pi\mathbb Z)^n$. For the exact metric $-\dd t^2+\sum_it^{2p_i}(\dd x^i)^2$ on $(0,\infty)\times\T^n$, with the frame $e_i=t^{-p_i}\partial_i$, one has $\alpha=1$, $t\,k=\diag(p_1,\dots,p_n)$ and $\gamma=0$, so that \eqref{eq:lapse} to \eqref{eq:gamma} hold with $\vp=0$. Condition (iii) is a normalisation. The content is in (iv) and (v): $t\,k$ has a limit, its derivatives along the frame and along $t\,\partial_t$ are negligible at the scale $t$, and so are the deviation of the lapse from $1$, the spatial connection coefficients and one further derivative of each. No rate is required, and nothing is assumed about symmetries, about the sum of the exponents or about field equations. The estimates are modelled on those that the theory of stable Big Bang formation establishes for solutions of the Einstein equations \cite{FRS,OPR,FR}.

For a symmetric $n\times n$ matrix $J$ with eigenvalues $p_1,\dots,p_n$ we put, as in \cite[Definition~1.2]{P3},
\[
\nf(J)=\min_{1\le i\le n}\ \sum_{j\neq i}p_j\,\bigl(1+p_i-p_j\bigr)
\]
(for $n=1$ the sum is empty and $\nf(J)=0$). For the exact Kasner-type metric, $t^{-2}\,\nf$ is the smallest value of the Ricci curvature on the null vectors $\ell$ with $\dd t(\ell)=1$ \cite[Lemma~9.1]{P3}. The big bang is called \emph{focusing} in \cite{P3} if $\nf(\kappa(x))>0$ for all $x$.

\begin{definition}\label{def:ext}
A \emph{$C^0$-extension} of a spacetime $(M,g)$ is a smooth isometric embedding $\iota:M\to\Mt$ into a Lorentzian manifold $(\Mt,\gt)$ of the same dimension, where $\Mt$ is a smooth manifold, $\gt$ is a continuous Lorentzian metric on $\Mt$, and the topological boundary $\partial\iota(M)$ of $\iota(M)$ in $\Mt$ is not empty.
\end{definition}

Manifolds are Hausdorff. Nothing else is assumed about $(\Mt,\gt)$: no connectedness, no second countability, no time orientation, no causality condition.

\begin{definition}\label{def:past}
Let $\iota:M\to\Mt$ be a $C^0$-extension of a time-oriented spacetime. The \emph{past boundary} $\partial^-\iota(M)$ is the set of points $\tilde p\in\partial\iota(M)$ for which there is a smooth curve $\tilde\gamma:[0,1]\to\Mt$, timelike at every parameter value including $0$, with $\tilde\gamma(0)=\tilde p$, $\tilde\gamma((0,1])\subset\iota(M)$ and $\iota^{-1}\circ\tilde\gamma|_{(0,1]}$ future directed. We call such a curve a \emph{past witness} at $\tilde p$. The spacetime $(M,g)$ is \emph{past $C^0$-inextendible} if no $C^0$-extension has $\partial^-\iota(M)\neq\emptyset$.
\end{definition}

These are Definitions~1.3 and~1.4 of \cite{P3}, which follow Sbierski \cite[Definitions~1.2--1.4]{S23}. In the spacetime of a Kasner-like big bang a past witness comes out of one point of the singularity:

\begin{lemma}\label{lem:label}
Let $\iota:M\to\Mt$ be a $C^0$-extension of the spacetime of a Kasner-like big bang and let $\tilde\gamma$ be a past witness. Write $\iota^{-1}(\tilde\gamma(\sigma))=(t(\sigma),x(\sigma))$ for $0<\sigma\le1$. Then $t(\sigma)$ is increasing and tends to $0$ as $\sigma\to0$, and $x(\sigma)$ converges in $N$ to a point $x_0$.
\end{lemma}

We call $x_0$ the \emph{label} of the past witness $\tilde\gamma$. The proof is in Section~\ref{sec:tools}.

\begin{theorem}[Local theorem]\label{thm:local}
Let $(M,g)$ be the spacetime of a Kasner-like big bang, and let $x_0\in N$ be a point at which
\[
p_1(x_0)<0\qquad\text{or}\qquad\nf\bigl(\kappa(x_0)\bigr)>0 .
\]
Then no $C^0$-extension of $(M,g)$ has a past witness with label $x_0$.
\end{theorem}

The condition is on the exponents at the single point $x_0$. If no exponent at $x_0$ is negative, then $\nf(\kappa(x_0))>0$ exactly when at least two exponents at $x_0$ are positive \cite[Lemma~9.1(c)]{P3}. So the hypothesis of Theorem~\ref{thm:local} says: \emph{at $x_0$ some direction expands towards the singularity, or at least two directions collapse.} It fails exactly when the exponents at $x_0$ are $(0,\dots,0,p)$ with $0\le p<1$; we call such a point \emph{exceptional}. For $n=1$ the hypothesis is $p_1(x_0)<0$.

\begin{theorem}[Global theorem]\label{thm:global}
Let $(M,g)$ be the spacetime of a Kasner-like big bang. In every $C^0$-extension of $(M,g)$ the label of every past witness is an exceptional point. In particular, if there is no exceptional point, that is, if at every point of $N$ at least one Kasner exponent is negative or at least two are positive, then $(M,g)$ is past $C^0$-inextendible.
\end{theorem}

The focusing big bangs of \cite[Theorem~1.5]{P3} are the case $\nf(\kappa(x))>0$ for all $x$. New relative to \cite{P3} are the local statement and the cases in which $\nf(\kappa(x))\le0$ somewhere and there are no exceptional points. Section~\ref{sec:earlier} describes the overlap with \cite{Mi,G,G2,KL} when an exponent is negative. A useful consequence follows.

\begin{corollary}[The sum of the exponents]\label{cor:einstein}
Let $(M,g)$ be the spacetime of a Kasner-like big bang whose exponents satisfy
\[
\sum_ip_i(x)\ge1\qquad\text{for all }x\in N .
\]
Then $(M,g)$ is past $C^0$-inextendible. In particular this holds when $\sum_ip_i=1$ everywhere, whatever the value of $\sum_ip_i^2$: for instance when $\sum_ip_i=\sum_ip_i^2=1$, the relations of the vacuum Kasner solutions.
\end{corollary}

In the title, a \emph{vacuum} Kasner-like Big Bang is one with $\sum_ip_i=1$ everywhere, the first of the vacuum Kasner relations, and the title is this case of Corollary~\ref{cor:einstein}. The reason is elementary: at an exceptional point the sum of the exponents is less than $1$. The relation $\sum_ip_i=1$ holds at the singularity of a solution of the Einstein equations whenever $t$ is the inverse of the mean curvature of the slices, whatever the matter. For the Einstein--scalar field equations one has in addition $\sum_ip_i^2=1-\Psi^2$, where $\Psi$ is the limit of the normalised time derivative of the field, and $\Psi=0$ is the vacuum case. Since $\nf=1-\sum_ip_i^2$ when the sum is $1$, the focusing theorem of \cite{P3} needed $\Psi\neq0$ at every point.

The theorem is sharp for exact models.

\begin{theorem}[Exact models]\label{thm:exact}
Let $n\ge1$, $t_1\in(0,\infty]$, and let $p_1,\dots,p_n<1$ be constants. The spacetime
\[
\Bigl((0,t_1)\times\T^n,\ \ -\dd t^2+\sum_{i=1}^nt^{2p_i}\,(\dd x^i)^2\Bigr)
\]
has a $C^0$-extension with a non-empty past boundary if and only if no $p_i$ is negative and at most one $p_i$ is positive.
\end{theorem}

The slices need not be compact; as in \cite[Corollary~1.7]{P3}, uniformity is inherited by covering spaces.

\begin{corollary}\label{cor:cover}
Let $(M,g)$ be the spacetime of a Kasner-like big bang, $M=(0,t_1)\times N$, let $\pi:N'\to N$ be a smooth covering map with $N'$ connected, and let $M'=(0,t_1)\times N'$ with the metric $(\mathrm{id}\times\pi)^*g$, time-oriented by $\partial_t$. Then Lemma~\ref{lem:label} holds for $M'$, and no $C^0$-extension of $M'$ has a past witness whose label $x_0'\in N'$ projects to a point $\pi(x_0')$ that is not exceptional. In particular, if $N$ has no exceptional point, $M'$ is past $C^0$-inextendible.
\end{corollary}

\begin{remark}\label{rem:c1}
As in \cite[Remark~1.6]{P3}, the proofs use the embedding $\iota$ only as a $C^1$ map with $\iota^*\gt=g$ and the curve $\tilde\gamma$ only as a $C^1$ curve, so all statements of Sections~1 to~\ref{sec:einstein} hold with these weaker requirements.
\end{remark}

The conclusions are about the past boundary only, and only about boundary points that are reached by a timelike curve. Whether a Kasner-like big bang that has exceptional points, but does not consist of them, can be extended is not decided here (Section~\ref{sec:limits}). We make no statement about exponents equal to or greater than $1$, and none about singularities at which $t\,k$ has no limit, such as oscillatory ones.

\subsection{Examples, and solutions of the Einstein equations}\label{sec:examples}

\emph{Exact metrics with variable exponents.} For smooth functions $p_1,\dots,p_n:\T^n\to(-\infty,1)$ the metric $-\dd t^2+\sum_it^{2p_i(x)}(\dd x^i)^2$ on $(0,t_1)\times\T^n$ is the metric of a Kasner-like big bang with exponents $p_i(x)$; this is shown in the proof of \cite[Corollary~1.8]{P3}, which uses the focusing condition only in its last step. By Theorem~\ref{thm:global} it is past $C^0$-inextendible as soon as at every $x$ one $p_i(x)$ is negative or two are positive. An example that \cite{P3} does not cover: for $n=3$ let
\[
p=\Bigl(\frac{1-2q}3,\ \frac{1+q}3,\ \frac{1+q}3\Bigr),\qquad q=\cos\Bigl(\frac{1-\cos x^1}4\Bigr).
\]
Then $\sum_ip_i=1$ and $\sum_ip_i^2=1-\frac23(1-q^2)$, so the exponents satisfy the vacuum relations exactly on the hypersurface $\{x^1=0\}$, where they are $(-\frac13,\frac23,\frac23)$, and the relations of a non-trivial scalar field elsewhere. Corollary~\ref{cor:einstein} applies.

\emph{The Schwarzschild singularity.} For $m>0$ and $0<r_0<2m$, the region $0<r<r_0$ of the Schwarzschild interior, with the Killing coordinate made periodic, is the spacetime of a Kasner-like big bang on $N=S^1\times S^2$ with exponents $(-\frac13,\frac23,\frac23)$ at every point, the singularity $r=0$ being at $t=0$ (Example~\ref{ex:schw}). So it has no $C^0$-extension through $r=0$ in the sense of Definition~\ref{def:past}, and by Corollary~\ref{cor:cover} neither has the region $0<r<r_0$ of the Schwarzschild interior itself. Sbierski \cite{S18} proves $C^0$-inextendibility of the maximal analytic Schwarzschild spacetime. Mosani \cite[Theorems~2--4]{Mos} gives a future obstruction for a class of globally hyperbolic warped-product black holes with static exterior, including Schwarzschild. Mosani, S\"amann and Solanki \cite[Theorem~1.2]{MSS} prove future $C^0$-inextendibility for ingoing Vaidya spacetimes with positive nondecreasing mass of divergent future integral, including constant positive mass on an unbounded future interval. Those results concern ambient black holes. Here we treat the truncated interior itself, with or without the periodic identification, reversing time to put the singularity in the past.

\emph{Stable Big Bang formation.} In \cite[Theorem~1.9 and Proposition~11.3]{P3} we verified Definition~\ref{def:class}, from the estimates stated in the sources, for the solutions of the Einstein equations constructed by Fournodavlos, Rodnianski and Speck \cite{FRS} and by Oude Groeniger, Petersen and Ringstr\"om \cite{OPR} and Franco-Grisales and Ringstr\"om \cite{FR}, and obtained past $C^0$-inextendibility where the limit $\Psi$ of the normalised time derivative of the scalar field vanishes nowhere. That restriction can now be dropped.

\begin{theorem}\label{thm:einstein}
Let $(M,g)$ be one of the following spacetimes, restricted to an open time interval $(0,t_1)$ and to a connected component of the spatial manifold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item A solution of the Einstein--scalar field equations on $(0,1]\times\T^n$, $n\ge3$, given by \cite[Theorem~6.1]{FRS}, or a vacuum solution on $(0,1]\times\T^3$ with polarised $U(1)$ symmetry given by \cite[Theorem~6.6]{FRS}. In both cases take the regularity index $N\ge\lfloor n/2\rfloor+7$ and assume the classical solution is $C^2$ as in \cite[Section~11.2]{P3}. Assume that at no point are the final exponents $q^{(\infty)}_I$ of \cite[(6.5)]{FRS} a permutation of $(1,0,\dots,0)$. This is the case for all initial data that are sufficiently close, in the norm of those theorems, to the data of the background Kasner solution. The scalar field may have zeros or vanish identically.
\item The past of the initial hypersurface in a solution of the Einstein--nonlinear scalar field equations given by \cite[Theorem~12]{OPR} or \cite[Theorem~11]{FR} from smooth initial data, for any $n\ge3$.
\end{enumerate}
Then $(M,g)$ is the spacetime of a Kasner-like big bang whose exponents satisfy $\sum_ip_i=1$ at every point, and hence it is past $C^0$-inextendible. Moreover every second countable, time-oriented Lorentzian manifold with a continuous metric that contains $(M,g)$ as an open subset with the same time orientation, and in which every inextendible timelike path meets one of the slices $\{t\}\times N$ of $M$, is past $C^0$-inextendible; this holds in particular when one of these slices is a Cauchy hypersurface.
\end{theorem}

The proof (Section~\ref{sec:einstein}) consists of \cite[Proposition~11.3]{P3}, where conditions (i) to (iv) of Definition~\ref{def:class} and the relation $\sum_ip_i=1$ were verified without any assumption on $\Psi$, and of Corollary~\ref{cor:einstein} and Proposition~\ref{prop:collar}. As in \cite{P3}, the existence theorems and the estimates of the sources are taken as they are stated; their proofs were not checked. In (a), without symmetry, the vacuum case requires $n\ge10$ for the sub-critical condition of \cite{FRS} to be satisfiable; with polarised $U(1)$ symmetry the vacuum solutions are in $3+1$ dimensions, they form an open set within the symmetry class, and one of their exponents is negative at each point. The remarks of \cite{P3} after its Theorem~1.9 on maximal globally hyperbolic developments apply unchanged: in (b) the sources state that every slice is a Cauchy hypersurface of the maximal development, which is therefore past $C^0$-inextendible; in (a) the last-slice conclusion concerns spacetimes as above containing the slab through $t=1$ with that slice Cauchy.

\subsection{The idea of the proof}\label{sec:idea}

For two points $P\ll R$ of a spacetime let $T(P,R)$ be the supremum of the lengths of the timelike curves from $P$ to $R$. The proof of \cite{P3} compared the volume of a small diamond with a power of the time separation of its tips, and its contradiction came from the Ricci curvature of the Kasner model. Here we use time separations only, between all pairs of points of a small diamond, and the contradiction comes from the full curvature of the model.

\emph{What an extension forces.} Suppose that a past witness $\tilde\gamma$ reaches a boundary point of a continuous extension. Take $A$ and $Q$ on $\tilde\gamma$, close to the boundary point and with $t(Q)/t(A)>1$ sufficiently close to $1$. Every timelike curve from $A$ to $Q$ can be deformed to $\tilde\gamma$ through timelike curves; this confines all of them to a small chart of the extension, in which the extended metric is close to a flat one \cite{P1,P2,P3}. So, in units of the size of the diamond, the time separation between any two points between $A$ and $Q$ is, up to an error that tends to zero, the Minkowski one (Lemma~\ref{lem:sep}).

\emph{What the singularity forces.} Choose $A$ at time $s$ and $Q$ at time $(1+\lambda)s$ with a small fixed $\lambda$. Measured in units of $s$, the geometry between them converges as $s\to0$, along subsequences, to that of an exact Kasner-type metric with the exponents of the label $x_0$ at times between $1$ and $1+\lambda$ (\cite[Proposition~4.1]{P3} and Lemma~\ref{lem:compare}). We look at the diamond in normal coordinates based at $A$, in a frame in which $Q$ is at rest, and in units of the proper time between $A$ and $Q$. The tips may be nearly null separated as seen from the foliation, so this frame may be boosted without bound; but curvature acts on two-vectors and is therefore amplified only by the square of the boost, which the change of units absorbs \cite{P2,P3}. So the metric in these coordinates converges to a limit $K_\infty$ (Lemma~\ref{lem:limitchart}).

\emph{Rigidity.} The normalised time separations between a countable dense set of interior chart points have subsequential limits given by the Minkowski separation of their limiting extension coordinates. Normal coordinates are rigid enough to conclude from this that $K_\infty$ is the Minkowski form itself at every point of the segment between the tips (Proposition~\ref{prop:rigid}). Then the Jacobi fields along that segment are the flat ones, and the Jacobi equation gives that the tidal matrix of the limit vanishes along the segment. Translated back: along the geodesic $\xb$ of the Kasner model that is the limit of the geodesics from $A$ to $Q$,
\[
\Riem(X,\xb,\xb,X')=0\qquad\text{for all }X,X'\text{ orthogonal to }\xb
\]
(Proposition~\ref{prop:tidal}). If the limit is timelike, this says that all tidal forces on a freely falling observer vanish, which a Kasner model with a non-zero exponent less than $1$ does not allow. If the limit is null, it says that the wave profile of the Penrose limit along that light ray vanishes. After normalising the tangent to have time component $1$ and multiplying by $u^2$, the trace is bounded below by $\nf$ by Lemma~\ref{lem:alg}(d). This settles the case $\nf(\kappa(x_0))>0$.

\emph{A light ray that passes the test.} For the exponents $(-\frac13,\frac23,\frac23)$ of the Schwarzschild singularity the light rays along the expanding direction have vanishing profile, and the exact extendible models with exponents $(p,0,\dots,0)$ have such rays along the collapsing direction. So the tidal test cannot be the whole proof when an exponent is negative. We continue the condition analytically along the light ray down to the singularity of the model and find that it can hold only if the ray moves along directions with negative exponents exclusively (Lemma~\ref{lem:convex}). For such a ray the time function $u$ of the model is a strictly convex function of the affine parameter. Now compare two consecutive time intervals on the witness: from time $s$ to $hs$ and from $hs$ to $h^2s$, where $h^2=1+\lambda$. In the extension chart, the fraction of the segment between the tips covered by time $hs$ tends along the chosen subsequence to the affine parameter fraction at time $h$ on the limiting ray. By convexity that ratio is strictly on one side: the later interval is shorter in the chart than $h$ times the earlier one, by a fixed factor. Iterating towards the singularity, the chart length of the interval from $s$ to $hs$, divided by $s$, would grow geometrically, whereas the lapse and the chart cones give a uniform bound (Lemma~\ref{lem:two} and Section~\ref{sec:neg}).

\subsection{Earlier work}\label{sec:earlier}

Sbierski \cite{S18} proved that the Schwarzschild spacetime is $C^0$-inextendible. Galloway and Ling \cite[Section~3.2, (3.3)]{GL} exhibit a continuous extension of two-dimensional open FLRW models by the change of coordinates underlying the one-direction example below. Galloway, Ling and Sbierski \cite{GLS} proved that future timelike geodesic completeness excludes a future boundary in globally hyperbolic spacetimes of class $C^2$. For the literature on big bangs in which all directions collapse at the same rate we refer to \cite{P1,P2,P3}. The results closest to the present ones are these.
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item \emph{Focusing big bangs.} \cite[Theorem~1.5]{P3} is Theorem~\ref{thm:global} under the condition $\nf(\kappa(x))>0$ for all $x$. The class, the rescaling, the uniform exponential chart, the confinement of timelike curves in the extension and the boost estimate are taken from there, and Section~\ref{sec:tools} only quotes them. The local form of the case $\nf(\kappa(x_0))>0$ is a small addition to \cite{P3}; the principal extension of \cite{P3} here is the case of a negative exponent with $\nf\le0$, which contains the vacuum relations.
\item \emph{Exact models with a negative exponent.} Miethke \cite[Section~3.1 and Theorems~4.1--4.3]{Mi} proves two-sided $C^0$-inextendibility for the vacuum Kasner metric on $(0,\infty)\times\R^n$, $n\ge3$, with a negative exponent. Gunara's main results \cite[Theorems~1.1 and~1.2]{G} concern horizon rigidity on Heisenberg quotients and future completeness. A separate criterion there already gives the entire negative-exponent direction of Theorem~\ref{thm:exact}, for all $n$ and without the vacuum relations.

Indeed, apply \cite[Proposition~3.6 and Corollary~4.4]{G} to the Euclidean cover of the torus, restricting the extension to the image together with a connected chart at the witness endpoint as in Section~\ref{sec:two}. For $T<\min(1,t_1)$ causal spatial length in the Euclidean reference metric up to $T$ is bounded by $\int_0^T t^{-\max_i p_i}\,\dd t\to0$. Upstairs, parametrise timelike paths with common endpoints by $t$ and interpolate their spatial coordinates linearly. The allowed velocities form a convex ellipsoid at each $t$, giving the required timelike homotopy. If $p_j<0$, every nonempty relatively compact open set upstairs contains two points whose ambient slice distance is at least $t^{p_j}|\Delta x^j|\to\infty$ for a fixed nonzero difference $\Delta x^j$. This proves the obstruction by that criterion. Proposition~4.7 of \cite{G} treats a particular vacuum three-torus whose quotient diameter shrinks. On Euclidean space, Gunara \cite[Theorem~1.6 and Corollary~1.7]{GB} gives a type I matrix criterion allowing moving eigendirections, which covers unit-lapse metrics uniformly comparable to Kasner powers below one with a negative exponent, without field equations.

The full equivalence in Theorem~\ref{thm:exact} can also be assembled from earlier results. For a negative exponent, Gunara \cite[Theorem~1.1(ii) and Remark~3.12]{G2} rules out accumulation even for sequences tending to a label in a coordinate patch, with all spatial factors $\ell_i=1$. Indeed $|\dd x^i/\dd t|\le t^{-p_i}$ is integrable at zero, so a witness has a limiting label and its tail stays in a convex coordinate patch. Restrict the embedding to this patch collar and the target to its image together with a connected chart about the endpoint. If necessary take the time-orientation cover as in Section~\ref{sec:two}. The collar lifts by its own future cones and the witness tail stays in one sheet over a sufficiently small ball, so its limit still contradicts nonaccumulation. When all exponents are nonnegative and at least two are positive, \cite[Theorem~1.5 and Lemma~9.1(c)]{P3} apply. One positive exponent with all others zero is handled by the circle extension in \cite[Proposition~10.4]{P3} times flat circles, restricted to the given time interval. The all-zero case extends smoothly. Thus the classification is a sharp consequence of our local result and the earlier constructions, without a claim of priority for the equivalence.
\item \emph{A negative exponent without symmetry.} The preprint \cite{KL}, which declares that it has no human author, states a local obstruction to continuous extensions for smooth $3+1$-dimensional collars in coordinates in which one coordinate exponent is negative, with exponents that are locally Lipschitz functions of the point, and allows non-compact slices. According to the AI referee of the run described in Section~\ref{sec:method}, who read its definition and main theorem, this covers locally the example with variable exponents and the Schwarzschild example of Section~\ref{sec:limits}; it does not contain Theorem~\ref{thm:local}, which is formulated for frames, in every dimension, for continuous exponents and without coordinates adapted to the exponents. We have read only the abstract and the statement of its main theorem and have not compared the methods.
\item \emph{The tidal test.} The preprint \cite{BKL}, declared there to be primarily AI-generated, constructs vacuum spacetimes with prescribed oscillatory singularities and proves that none of its past inextendible causal curves has an accumulation point in a continuous extension \cite[Theorem~10.3]{BKL}. Its argument already contains the chain that we use up to Proposition~\ref{prop:tidal}: it replaces an accumulating curve by an axis, compares all time separations inside rescaled diamonds, uses the rigidity of flat midpoints, forces the whole transverse tidal form to vanish along a geodesic that may be null, and concludes, for $3+1$-dimensional vacuum Kasner limits with distinct exponents, from the conserved momenta of the geodesic. It assumes smooth convergence of the rescaled metrics along subsequences. We credit this chain to \cite{BKL}. In \cite[Proposition~8.1]{Chaos}, a confined family of curves and smooth Kasner limits give the corresponding four-event second-difference argument. The proof of \cite[Theorem~224.1]{Stab} also selects a single sequence along each curve and treats a possibly null limiting geodesic. Both follow-ups concern the specific oscillating ends constructed there.

The spacetimes of Definition~\ref{def:class} need not have smooth rescaled limits. We control the connection and curvature arrays in a frame and derive rigidity using uniform convergence of the metric in boosted normal coordinates. The exponents may coincide, in arbitrary dimension and without field equations. We know of no precedent for the comparison of consecutive intervals that resolves the surviving null case.
\item \emph{Null tidal profiles.} That the curvature seen along a null geodesic is the wave profile of its Penrose limit, and the form of these profiles near power-law singularities, are classical; see Blau, Borunda, O'Loughlin and Papadopoulos \cite{BBOP}.
\item \emph{Null boundaries.} Chru\'sciel and Klinger \cite[Theorem~1.2 and Proposition~1.4]{CK} show that for a globally expanding past singularity the boundary of a continuous past extension is null at differentiability points and rule out compact boundary under those hypotheses. Sbierski \cite{S18} uses spacelike diameter in the Schwarzschild problem. In our class even a negative exponent need not prevent the intrinsic diameter of a coordinate box from tending to zero (Example~\ref{ex:box}). A diameter argument would then need a different choice of regions.
\item \emph{Confinement.} G\"unther \cite[Lemma~2.3]{Gu} identifies a timelike homotopy class diamond with a local chronological diamond under a compact-containment condition in a smooth timelike simply connected neighbourhood. In the Kerr problem Gunara \cite[Lemma~3.4 and Theorem~3.5]{GK} confines causal homotopies with fixed endpoints to a chart and bounds lengths in the terminal class by a constant times the coordinate time difference. These local arguments require no global causality of the target.
\item \emph{Volume and distance.} Le \cite[Theorems~1.7--1.8]{Le} uses the asymptotic ratio of diamond volume to a power of time separation to obstruct strongly causal extensions, with a local null nonaccumulation condition at $C^0$ regularity and no such extra condition at Lipschitz regularity. In the FLRW application \cite[Theorems~1.8 and~1.10]{LeF}, Le obtains local obstructions for ranges of power-law behaviour and identifies critical exponents for the Lipschitz test in the spatially flat case. Here we compare time separations alone and impose no causality condition on the extension.
\item \emph{Solutions of the Einstein equations.} For the solutions of Theorem~\ref{thm:einstein} the sources prove curvature blow-up and hence $C^2$-inextendibility; \cite[Theorem~1.9]{P3} gave the continuous statement where $\Psi\neq0$.
\end{itemize}
The searches of the literature (arXiv, Hexagon, GitHub, and the index of the repository \cite{OAI}, up to 1 January 2027 UTC) were done by AI systems and cannot be exhaustive. They found no statement of Theorem~\ref{thm:local} or of Theorem~\ref{thm:global} beyond the focusing case, and no earlier use of the comparison of two consecutive intervals.

\subsection{How this paper was produced}\label{sec:method}

This paper is primarily AI-generated. The proof of Theorem~\ref{thm:local} was found and first written by a multi-agent run of the AI system GPT-6.3 Astra (at its ``Ultra'' setting), working from a brief that asked for past inextendibility, for $n\ge2$ and a power rate of convergence, when at every point either $\nf>0$ or the vacuum relations hold; the run found that the local statement with the hypothesis of Theorem~\ref{thm:local} holds, found the comparison of two consecutive intervals, ran two rounds of its own AI referees on its text, and searched the literature. The AI system Claude (Fable 5.2) read that proof in full, checked the algebra of Sections~\ref{sec:alg} and~\ref{sec:neg} by hand and by an exact-arithmetic program (\texttt{anc/tidal\_check.py}), and then wrote the present text, in which the construction is rebuilt on the lemmas of \cite{P3} and every step that is not quoted from \cite{P3} is derived again: Sections~\ref{sec:sep} to~\ref{sec:neg}. In doing so it replaced the power rate by an arbitrary modulus, included $n=1$ and covering spaces, noticed Corollary~\ref{cor:einstein}, and drew the consequences for solutions of the Einstein equations from \cite[Proposition~11.3]{P3}; the statement of \cite[Theorem~6.6]{FRS} was read for this purpose. The run also audited solution families and a statement about extensions to the future (Remarks~\ref{rem:further} and~\ref{rem:fu}). One further independent AI referee read the rewritten proof printed here. Its findings are incorporated in this version, including the corrected time-separation estimate, the hypotheses for the Einstein applications and the explicit reduction in Section~\ref{sec:two}. No human expert has read the proofs. A Lean formalisation is in progress. Nothing in this version is machine-checked. The lemmas quoted from \cite{P3} have the status described there: they were refereed by AI systems; the main theorem of \cite{P3} has been formalised in Lean, but by a different route, so that the formal check does not certify those lemmas as written. The author chose the problem and directed the work.

\subsection{Conventions}\label{sec:conv}

We use the conventions of \cite[Section~1.7]{P3}. Let $(M,g)$ be a time-oriented spacetime of dimension $d=n+1$. A \emph{timelike path} in $M$ is a piecewise $C^1$ curve all of whose one-sided tangent vectors are timelike and future directed. For $P,R\in M$ we write $P\ll R$ if there is a timelike path in $M$ from $P$ to $R$, and put $I(P,R)=\{B\in M:\ P\ll B\ll R\}$. For $P\ll R$, $T(P,R)$ is the supremum of the $g$-lengths of the timelike paths in $M$ from $P$ to $R$; we put $T(P,R)=0$ if $P\ll R$ does not hold. Points of $\R^{1+n}=\R\times\R^n$ are written $(x_0,\vec x)$, or $(Y^0,\vec Y)$; $E_0=(1,0,\dots,0)$; $\epsilon_1,\dots,\epsilon_n$ are the standard basis vectors of $\{0\}\times\R^n$, identified with those of $\R^n$; $\eta=\diag(-1,1,\dots,1)$ is the Minkowski form; $|\cdot|$ is the Euclidean norm of vectors and of arrays of components; $\|\cdot\|$ is the operator norm of matrices and bilinear forms; $B_r$ is the open ball of radius $r$ about $0$. For $X\in\R^{1+n}$ we put
\[
d_0(X)=\sqrt{-\eta(X,X)}\ \ \text{if }X^0>0\text{ and }\eta(X,X)<0,\qquad d_0(X)=0\ \ \text{otherwise.}
\]
The curvature tensor of a metric is $R(X,Y)Z=\nabla_X\nabla_YZ-\nabla_Y\nabla_XZ-\nabla_{[X,Y]}Z$, $\Riem(X,Y,Z,W)=g(R(X,Y)Z,W)$. An \emph{algebraic curvature tensor} on $\R^{1+n}$ is a $4$-linear form $\rho$ with $\rho(X,Y,Z,W)=-\rho(Y,X,Z,W)=-\rho(X,Y,W,Z)=\rho(Z,W,X,Y)$. We write $\fA$ for the space of $4$-linear forms on $\R^{1+n}$ that are antisymmetric in their first two and in their last two arguments. For a linear map $\Pi$ of $\R^{1+n}$ and $\rho\in\fA$, $\Pi^*\rho(u_1,u_2,u_3,u_4)=\rho(\Pi u_1,\Pi u_2,\Pi u_3,\Pi u_4)$. Indices $I,J,K,L$ and $i,j,l,m$ run from $1$ to $n$, indices $a,b,c,e$ from $0$ to $n$ (the letter $a$ also labels the patches $U_a$), and repeated spatial indices are summed.

\section{The tools from the earlier paper}\label{sec:tools}

Throughout Sections~\ref{sec:tools} to~\ref{sec:neg}, $(M,g)$ is the spacetime of a Kasner-like big bang with $n\ge1$. We collect what we use from \cite{P3}. Everything in this section is proved there for every Kasner-like big bang; the focusing condition is not used in \cite{P3} before its Section~9.

\subsection*{Cones and boosts}

\emph{\cite[Lemma~2.1]{P3}.} Let $k$ be a symmetric bilinear form on $\R^{1+n}$ with $\|k-\eta\|\le e\le1/8$, and $L=L_e=\sqrt{(1+e)/(1-e)}\le6/5$. For $U=(a,\vec b)$,
\begin{equation}\label{eq:cone}
(1-e)\bigl(a^2-L^2|\vec b|^2\bigr)\ \le\ -k(U,U)\ \le\ (1+e)\bigl(a^2-|\vec b|^2/L^2\bigr).
\end{equation}
So $k$ is Lorentzian; every $k$-timelike vector has $a\neq0$ and $|\vec b|<L|a|$; every vector with $|\vec b|<|a|/L$ is $k$-timelike; and the $k$-timelike vectors with $a>0$ form one of the two components of the set of $k$-timelike vectors.

For $v\in\R^n$ with $|v|<1$ let $\gamma_v=(1-|v|^2)^{-1/2}$ and let $\Lambda_v$ be the boost with velocity $v$: $\Lambda_0$ is the identity, and for $v\ne0$, with $\omega=v/|v|$,
\begin{equation}\label{eq:boost}
\Lambda_v(x_0,\vec x)=\Bigl(\gamma_v\bigl(x_0+v\cdot\vec x\bigr),\ \ \vec x+\bigl[(\gamma_v-1)\,\omega\cdot\vec x+\gamma_v|v|\,x_0\bigr]\omega\Bigr).
\end{equation}
It preserves $\eta$, $\Lambda_vE_0=\gamma_v(1,v)$, $\|\Lambda_v\|\le2\gamma_v$, and $\Lambda_v$ fixes the vectors $(0,\vec x)$ with $\vec x\cdot v=0$. \emph{\cite[Lemma~2.3]{P3}:} for $\rho\in\fA$,
\begin{equation}\label{eq:boostbound}
|\Lambda_v^*\rho|\le4\gamma_v^2\,|\rho| .
\end{equation}

\subsection*{The foliation near the singularity}

Replacing $\vp(t)$ by $\sup_{0<t'\le t}\vp(t')$ and decreasing $t_0$, we assume that $\vp$ is non-decreasing and $\vp\le1/2$; then $1/2\le\alpha\le3/2$ on $(0,t_0]\times N$. With $a_I=e_I(\log\alpha)$, on $(0,t_1)\times U_a$ \cite[Lemma~3.1]{P3}
\begin{equation}\label{eq:conn}
\nabla_{e_0}e_0=a_Ie_I,\qquad\nabla_{e_0}e_I=a_Ie_0,\qquad\nabla_{e_I}e_0=k_{IJ}e_J,\qquad\nabla_{e_I}e_J=k_{IJ}e_0+\gamma_{IJL}e_L,
\end{equation}
and $k_{IJ}=k_{JI}$. There are numbers $M_*<1\le M_\kappa$ with $-M_\kappa\le p_i(x)\le M_*$ for all $x$ and $i$ \cite[Lemma~3.2]{P3}, and we fix $q$ with $\max(M_*,0)<q<1$. There is $t_2\in(0,t_0]$ such that \cite[Lemma~3.3]{P3}
\begin{equation}\label{eq:expand}
h_v\le(v/t)^{2q}\,h_t\qquad(0<t\le v\le t_2).
\end{equation}
Let $h_{\rm ref}=h_{t_2}$ and $d_{\rm ref}$ its distance function. \emph{\cite[Lemma~3.4]{P3}:} along a timelike path in $M$ the coordinate $t$ increases strictly; if $(t,x)$ and $(t',x')$ lie on a timelike path, the first one earlier, and $t'\le t_2$, then
\begin{equation}\label{eq:speed}
d_{\rm ref}(x,x')\le C_{\rm ref}\bigl(t'^{\,1-q}-t^{1-q}\bigr).
\end{equation}
Here one may take $C_{\rm ref}=3t_2^q/(2(1-q))$, by integrating the bound $\frac32(t_2/t)^q$ on spatial speed from \eqref{eq:expand} and the lapse bound.

\emph{Rescaling.} For $s>0$ let $g_s=s^{-2}g$ and $u=t/s$. On a patch, the frame $f_c=s\,e_c$ $(c=0,\dots,n)$ is orthonormal for $g_s$. The \emph{observer norm} $|X|_{\obs}$ of a tangent vector is the Euclidean norm of its components in the frame $f$; it does not depend on the patch, and it defines the \emph{observer length} of curves at scale $s$. As in \cite[Section~3]{P3} we fix compact sets $K_a\subset U_a$ whose interiors cover $N$, a number $\varrho>0$ and for every $x\in N$ an index $a(x)$ such that the $d_{\rm ref}$-ball of radius $\varrho$ about $x$ lies in $K_{a(x)}$, and a non-decreasing function $\omega_\kappa$ with $\omega_\kappa(\delta)\to0$ as $\delta\to0$ and $|\kappa(x)-\kappa(x')|\le\omega_\kappa(d_{\rm ref}(x,x'))$ for $x,x'$ in the same $K_a$. We put
\[
\delta(s)=(2t_2)^q\,s^{1-q},\qquad\rho(s)=\vp(2s)+\omega_\kappa(\delta(s)),
\]
and fix $s_1\in(0,t_2/2)$ with $\delta(s_1)<\varrho$. For $s\le s_1$ and $x_A\in N$ the point $A=(s,x_A)$ is called a \emph{base point}; for it we use the frames of the patch $a(x_A)$, and we put
\[
\cZ(A)=\bigl\{(t,x)\in M:\ |t/s-1|\le\tfrac12,\ \ d_{\rm ref}(x,x_A)\le\tfrac14\delta(s)\bigr\},\qquad J_A=\kappa(x_A).
\]
\emph{Constants} $C,C',\dots$ depend only on $n$ and $M_\kappa$ unless said otherwise.

\emph{Curvature.} For a symmetric $n\times n$ matrix $J$ let $\cP(J)$ be the algebraic curvature tensor on $\R^{1+n}$ with
\begin{equation}\label{eq:model}
\cP(J)_{i00j}=(J-J^2)_{ij},\qquad\cP(J)_{ij0l}=0,\qquad\cP(J)_{ijlm}=J_{jl}J_{im}-J_{il}J_{jm}.
\end{equation}
For $J=\diag(p_1,\dots,p_n)$, $u^{-2}\cP(J)$ is the array of the components of the curvature tensor of $-\dd u^2+\sum_iu^{2p_i}(\dd y^i)^2$ in the frame $\partial_u,u^{-p_i}\partial_{y^i}$. \emph{\cite[Proposition~4.1]{P3}:} there is a constant $C_0$ such that for every base point $A=(s,x_A)$, at every point of $\cZ(A)$, the connection coefficients of the frame $f$ are bounded by $4M_\kappa$ and the components $R^{(s)}_{abce}=\Riem_s(f_a,f_b,f_c,f_e)$ of the curvature tensor of $g_s$ satisfy
\begin{equation}\label{eq:curv}
\bigl|R^{(s)}-u^{-2}\,\cP(J_A)\bigr|\le C_0\,\rho(s).
\end{equation}

\subsection*{The exponential chart}

For a base point $A$ and $V\in\R^{1+n}$ let $\Phi_A(V)=\exp_A\bigl(\sum_cV^cf_c(A)\bigr)$ and $G_V(z)=\Phi_A(zV)$. There are constants $r_1\in(0,1/16]$, $r_2\in(0,r_1]$ and numbers $s_*\in(0,s_1)$, $r_0\in(0,r_2]$, the last two depending on the given big bang, with the following properties for base points $A=(s,x_A)$.
\begin{enumerate}[label=\textup{(E\arabic*)},leftmargin=2.8em]
\item \cite[Lemma~5.1]{P3} For $|V|\le r_1$ the geodesic $G_V$ is defined on $[0,1]$ and lies in $\cZ(A)$. The components $\xi(z)$ of $\dot G_V(z)$ in the frame $f$ satisfy $\dot\xi^e=-\Gamma^e_{ab}\xi^a\xi^b$, where $\nabla_{f_a}f_b=\Gamma^c_{ab}f_c$, and $|\xi(z)|\le2|V|$; and $\dd u/\dd z=\xi^0/\alpha$ along $G_V$. If $\bar E_c(z)=\Pi^b{}_c(z)f_b$ is the parallel transport of $f_c(A)$ along $G_V$, then $\dot\Pi^b{}_c=-\Gamma^b_{ae}\xi^a\Pi^e{}_c$ and $\|\Pi(z)-I\|\le C|V|$.
\item \cite[Lemma~5.2]{P3} For $|V|\le r_1$ and $U\in\R^{1+n}$, $\dd\Phi_A|_V(U)=\sum_cj^c(1)\bar E_c(1)$, where
\begin{equation}\label{eq:jacobi}
j(0)=0,\qquad j'(0)=U,\qquad\eta\bigl(j''(z),w\bigr)=-\bar R(z)(j(z),V,V,w)\quad\text{for all }w\in\R^{1+n},
\end{equation}
and $\bar R(z)\in\fA$ is the array $\bar R(z)_{bace}=\Riem_s(\bar E_b,\bar E_a,\bar E_c,\bar E_e)|_{G_V(z)}$; it satisfies $|\bar R(z)|\le C$.
\item \cite[Proposition~5.4]{P3} If $s\le s_*$, then $\Phi_A$ is a $C^1$ diffeomorphism of $B_{r_0}$ onto an open neighbourhood $\cN(A)$ of $A$, with inverse $\log_A$.
\item \cite[Lemma~5.6]{P3} Put $\lambda_0=r_0/8$. Let $s\le s_*$, $0<\lambda\le\lambda_0$ and $P\in M$ with $A\ll P$ and $t(P)\le(1+\lambda)s$. Then every timelike path from $A$ to $P$ lies in $\cN(A)$; $W=\log_AP$ satisfies $|W|\le6\lambda$, $\eta(W,W)<0$, $W^0>0$ and $t(P)/s-1\le4|W|$; and
\[
T(A,P)=s\sqrt{-\eta(W,W)},
\]
the path $z\mapsto\Phi_A(zW)$ being a timelike path from $A$ to $P$ of this length.
\item \cite[Lemma~5.7]{P3} In the situation of \textup{(E4)}, for every timelike path $c:[0,1]\to M$ from $A$ to $P$ there is a family $(c_\theta)_{0\le\theta\le1}$ of timelike paths in $M$ from $A$ to $P$, with $(\theta,\tau)\mapsto c_\theta(\tau)$ continuous on $[0,1]^2$, $c_0=c$ and $c_1(\tau)=\Phi_A(\tau W)$.
\end{enumerate}
In \eqref{eq:jacobi} we have written equation~(9) of \cite{P3} in invariant form.

\subsection*{The chart in the rest frame of a diamond}

Let $A$ be a base point with $s\le s_*$, $0<\lambda\le\lambda_0$, and $P\in M$ with $A\ll P$ and $t(P)\le(1+\lambda)s$. Write $W=\log_AP$ as
\[
W=H\,(1,v),\qquad H=W^0>0,\quad|v|<1,\qquad D=\sqrt{-\eta(W,W)}=H/\gamma_v,\qquad\Lambda=\Lambda_v ,
\]
so that $W=D\Lambda E_0$ and $T(A,P)=sD$. Let $\BB=B_5\subset\R^{1+n}$ and
\[
F(Y)=\Phi_A(D\Lambda Y),\qquad K=D^{-2}F^*g_s .
\]
\emph{\cite[Proposition~7.1]{P3}:} there are a constant $C_1\ge1$ and a number $H_0\in(0,r_0/10)$, depending only on $n$, $M_\kappa$ and $r_0$, such that if $H\le H_0$, then
\begin{enumerate}[label=\textup{(F\arabic*)},leftmargin=2.8em]
\item $F$ is a $C^1$ diffeomorphism from $\BB$ onto an open subset of $\cN(A)$, $F(0)=A$, $F(E_0)=P$;
\item $\|K_Y-\eta\|\le C_1H^2\le1/8$ for $Y\in\BB$;
\item $K_{zY}(Y,Y)=\eta(Y,Y)$ for $Y\in\BB$ and $0\le z\le1$;
\item a tangent vector $X$ at $Y\in\BB$ is $K$-timelike with positive $0$-component if and only if $\dd F_Y(X)$ is timelike and future directed in $M$.
\end{enumerate}
In (F4) the direction ``only if'' is \cite[Proposition~7.1(e)]{P3}. Conversely, if $\dd F_Y(X)$ is timelike and future directed, then $X$ is $K$-timelike because $F^*g_s=D^2K$, and its $0$-component is not negative, since otherwise $-X$ would be mapped to a future-directed vector. A piecewise $C^1$ path in $\BB$ whose one-sided tangents are $K$-timelike with positive $0$-component is called \emph{$K$-upward}. By (F4), $F$ maps the $K$-upward paths in $\BB$ to the timelike paths of $M$ that lie in $F(\BB)$, bijectively, and the $g$-length of the image is $sD$ times the $K$-length.

\subsection*{The extension}

Let $\iota:M\to\Mt$ be a $C^0$-extension, in the wider sense of Remark~\ref{rem:c1}, and $\tilde\gamma$ a past witness at $\tilde p\in\partial^-\iota(M)$. As in \cite[Section~6]{P3}, $\iota$ is a $C^1$ diffeomorphism onto the open set $\iota(M)$, and \emph{we identify $M$ with $\iota(M)$}.

\begin{proof}[Proof of Lemma~\ref{lem:label}]
The first statement is \cite[Lemma~6.1]{P3}. For $0<\sigma<\sigma'$ with $t(\sigma')\le t_2$, \eqref{eq:speed} gives $d_{\rm ref}(x(\sigma),x(\sigma'))\le C_{\rm ref}\,t(\sigma')^{1-q}$, which tends to $0$ with $\sigma'$. So $x(\sigma)$ is a Cauchy family as $\sigma\to0$, and $N$ is compact.
\end{proof}

By \cite[Lemma~6.2]{P3} there are a reparametrisation $\beta(b)=\tilde\gamma(b/\kappa_0)$ of the witness, with $\kappa_0=\sqrt{-\gt_{\tilde p}(\tilde\gamma'(0),\tilde\gamma'(0))}>0$, and a $C^1$ chart $\varphi$ of $\Mt$ around $\tilde p$, with values in $(-b_0,b_0)\times B_{r_c}$, such that $\varphi(\tilde p)=0$, $\varphi(\beta(b))=(b,0)$ for $0\le b<b_0$, and the components $\kt$ of $\gt$ in this chart are continuous with $\kt(0)=\eta$. We identify the domain of $\varphi$ with its image. As in \cite[Section~6]{P3} we fix $b_*\in(0,b_0)$ and $r\in(0,2b_*]$ such that $\|\kt(x)-\eta\|\le1/8$ for $|x_0|\le b_*$, $|\vec x|\le2b_*$, and such that the lid $\{b_*\}\times\overline B_r$ lies in $M$; we put $Z=(-b_*,b_*)\times B_r$ and call a piecewise $C^1$ path in $Z$ \emph{upward} if its one-sided tangents are $\kt$-timelike with positive $x_0$-component. Then:
\begin{enumerate}[label=\textup{(X\arabic*)},leftmargin=2.8em]
\item \cite[Lemma~6.3(d)]{P3} For $0<b<b_*$, every upward path in $Z$ that starts at $\beta(b)$ is a timelike path in $M$.
\item \cite[Lemma~6.4]{P3} There is $b_1\in(0,\min(b_*,r/2))$ with $t(\beta(b))<s_*$ for $0<b<b_1$. Call a pair $(A,Q)$ \emph{admissible} if $A=\beta(b_A)$, $Q=\beta(b_Q)$, $0<b_A<b_Q<b_1$ and $t(Q)\le(1+\lambda_0)\,t(A)$, and put $\Delta=b_Q-b_A$ and $K(A,Q)=[b_A,b_Q]\times\overline B_{2\Delta}$, a compact convex subset of $Z$. Then every timelike path in $M$ from $A$ to $Q$ is an upward path in $K(A,Q)$.
\end{enumerate}
By Lemma~\ref{lem:label} the function $b\mapsto t(\beta(b))$ is continuous and strictly increasing on $(0,b_0)$ and tends to $0$ as $b\to0$. So for every sufficiently small $t>0$ there is exactly one parameter $a(t)$ with
\begin{equation}\label{eq:adef}
t\bigl(\beta(a(t))\bigr)=t ,
\end{equation}
the function $a$ is strictly increasing, and $a(t)\to0$ as $t\to0$. The spatial part of $\beta(a(t))$ tends to the label $x_0$ of $\tilde\gamma$ as $t\to0$.

\section{Time separations inside a small diamond}\label{sec:sep}

In this section a $C^0$-extension and a past witness are fixed, with the notation of the end of Section~\ref{sec:tools}. In \cite[Proposition~6.5]{P3} the flat chart was used to compare volumes with time separations from the lower tip. Here we need the time separations between all pairs of points of the diamond.

\begin{lemma}\label{lem:sep}
Let $(A,Q)$ be an admissible pair, let $e$ be the supremum of $\|\kt-\eta\|$ over $[0,b_Q]\times\overline B_{2b_Q}$, and $L=L_e$. Let $P,R\in I(A,Q)\cup\{A,Q\}$ and write $R-P=(l,y)\in\R\times\R^n$ in the chart. Then $P,R\in K(A,Q)$, and:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item If $P\ll R$, then $l>0$, $|y|<Ll$ and $T(P,R)\le\sqrt{(1+e)\bigl(l^2-|y|^2/L^2\bigr)}$.
\item If $l>L|y|$, then $P\ll R$ and $T(P,R)\ge\sqrt{(1-e)\bigl(l^2-L^2|y|^2\bigr)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
The set $[0,b_Q]\times\overline B_{2b_Q}$ contains $K(A,Q)$ and lies in the region where $\|\kt-\eta\|\le1/8$, so $e\le1/8$. A point of $I(A,Q)$ lies on a timelike path from $A$ to $Q$, hence in $K(A,Q)$ by (X2).

(a) Let $c$ be a timelike path in $M$ from $P$ to $R$. Preceded by a timelike path from $A$ to $P$ (if $P\neq A$) and followed by one from $R$ to $Q$ (if $R\neq Q$) it is a timelike path from $A$ to $Q$. By (X2), $c$ is an upward path in $K(A,Q)$. By \eqref{eq:cone} we can parametrise it by $x_0$, over an interval of length $l>0$, with velocity $\vec w=\dd\vec x/\dd x_0$, $|\vec w|<L$; hence $|y|<Ll$. By \eqref{eq:cone} and the concavity of $\vec w\mapsto\sqrt{1-|\vec w|^2/L^2}$ on the ball $|\vec w|<L$ (Jensen's inequality), the length of $c$ is at most
\[
\sqrt{1+e}\int\sqrt{1-|\vec w|^2/L^2}\,\dd x_0\ \le\ \sqrt{1+e}\;l\,\sqrt{1-|y|^2/(lL)^2}.
\]

(b) The straight segment from $P$ to $R$ lies in the convex set $K(A,Q)$, and its velocity with respect to $x_0$ has norm $|y|/l<1/L$. By \eqref{eq:cone} it is an upward path, of length at least $\sqrt{1-e}\,\sqrt{l^2-L^2|y|^2}$. Precede it by a timelike path in $M$ from $A$ to $P$ (if $P\ne A$), which is an upward path in $K(A,Q)$ by (X2). The result is an upward path in $Z$ that starts at $A$, hence a timelike path in $M$ by (X1). So the segment is a timelike path in $M$ from $P$ to $R$.
\end{proof}

For an admissible pair $(A,Q)$ and $P\in I(A,Q)\cup\{A,Q\}$ we put, in the chart,
\[
\mathsf Z(P)=\frac{P-A}{\Delta}\ \in\ [0,1]\times\overline B_2 ;\qquad\mathsf Z(A)=0,\quad\mathsf Z(Q)=E_0 .
\]

\begin{corollary}\label{cor:sep}
Let $(A_k,Q_k)$ be admissible pairs with $b_{Q_k}\to0$, with separations $\Delta_k$ and maps $\mathsf Z_k$, and let $P_k,R_k\in I(A_k,Q_k)\cup\{A_k,Q_k\}$ with $\mathsf Z_k(P_k)\to U$ and $\mathsf Z_k(R_k)\to U'$. Then
\[
\frac{T(P_k,R_k)}{\Delta_k}\ \longrightarrow\ d_0(U'-U),
\]
and if $d_0(U'-U)>0$, then $P_k\ll R_k$ for all large $k$. In particular $T(A_k,Q_k)/\Delta_k\to1$.
\end{corollary}

\begin{proof}
The numbers $e_k$ of Lemma~\ref{lem:sep} tend to $0$, because $\kt$ is continuous with $\kt(0)=\eta$, and $L_k=L_{e_k}\to1$. Let $(l_k,y_k)=\mathsf Z_k(R_k)-\mathsf Z_k(P_k)\to(l,y)=U'-U$; the lemma applies to $(\Delta_kl_k,\Delta_ky_k)$. If $l>|y|$, then $l_k>L_k|y_k|$ for large $k$, and (b) and (a) give $P_k\ll R_k$ and two bounds for $T(P_k,R_k)/\Delta_k$ that both tend to $\sqrt{l^2-|y|^2}$. If $l\le|y|$, consider the indices with $P_k\ll R_k$. For these, (a) gives $l_k>0$, $|y_k|<L_kl_k$ and
\[
0\le T(P_k,R_k)^2/\Delta_k^2\le(1+e_k)(l_k^2-|y_k|^2/L_k^2).
\]
If there are infinitely many such indices, then $l\ge0$, so the upper bound tends to $l^2-|y|^2\le0$. At every other index $T(P_k,R_k)=0$ by definition.
\end{proof}

\section{The Kasner model as a limit}\label{sec:model}

\subsection{The model in a frame}

For a symmetric $n\times n$ matrix $J$ and $u>0$ let $\Gamma^J(u)$ be the array with the components
\[
\Gamma^L_{I0}=J_{IL}/u,\qquad\Gamma^0_{IJ}=J_{IJ}/u\qquad(I,J,L\ge1),
\]
all others being zero, and $\Gamma^J(u)(\xi,\zeta)^c=\sum_{a,b}\Gamma^c_{ab}\xi^a\zeta^b$. By \eqref{eq:conn}, for $J=\diag(p_1,\dots,p_n)$ these are the connection coefficients of the metric $-\dd u^2+\sum_iu^{2p_i}(\dd y^i)^2$ in the frame $f_0=\partial_u$, $f_i=u^{-p_i}\partial_{y^i}$. The \emph{model system} with matrix $J$ and initial vector $V\in\R^{1+n}$ is
\begin{equation}\label{eq:modelsys}
\begin{gathered}
\xi'=-\Gamma^J(u)(\xi,\xi),\qquad\Pi'=-\Gamma^J(u)(\xi,\Pi),\qquad u'=\xi^0,\\
\xi(0)=V,\qquad\Pi(0)=I,\qquad u(0)=1,
\end{gathered}
\end{equation}
for a vector $\xi$, a matrix $\Pi$ (the equation holds for each column) and a number $u$, as functions of $z\in[0,1]$. Written out, the first equation is
\begin{equation}\label{eq:modelgeo}
(\xi^0)'=-u^{-1}\,\vec\xi^{\,\tp}J\vec\xi,\qquad\vec\xi\,'=-u^{-1}\,\xi^0\,J\vec\xi .
\end{equation}
For diagonal $J$ the system describes a geodesic of the model metric that starts at time $u=1$, its velocity $\xi$ in the frame $f$, and the parallel transport $\Pi$ of the frame along it.

\begin{lemma}\label{lem:modelsys}
Let $\|J\|\le M_\kappa$ and $|V|\le r_1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item The solution of \eqref{eq:modelsys} exists on $[0,1]$, with $|\xi|\le2|V|$, $|u-1|\le1/8$ and $\|\Pi-I\|\le C|V|$.
\item $\Pi(z)$ preserves $\eta$, and $\xi(z)=\Pi(z)V$. In particular $\eta(\xi,\xi)=\eta(V,V)$ and $\xi(z)\ne0$ if $V\ne0$. If $V^0>0$ and $\eta(V,V)\le0$, then $\xi^0>0$ on $[0,1]$.
\item If $J=\diag(p_1,\dots,p_n)$, then $u^{p_i}\xi^i$ is constant for each $i\ge1$.
\item If $O$ is an orthogonal $n\times n$ matrix and $\hat O=\diag(1,O)$, then $(\hat O\xi,\hat O\Pi\hat O^{-1},u)$ is the solution of the model system with matrix $OJO^{\tp}$ and initial vector $\hat OV$, and $\cP(OJO^{\tp})=(\hat O^{-1})^*\cP(J)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) As long as $1/2\le u\le3/2$ the components of $\Gamma^J(u)$ are bounded by $2M_\kappa$, so $|\xi'|\le C_\Gamma|\xi|^2$ with the constant $C_\Gamma=4M_\kappa(n+1)^{3/2}$ of the proof of \cite[Lemma~5.1]{P3}, where $r_1\le\min(1/16,1/(4C_\Gamma))$. Hence $|\xi(z)|\le|V|/(1-C_\Gamma|V|z)<2|V|$ and $|u-1|\le2|V|\le1/8$ as long as the solution exists, and it can be continued to $[0,1]$. The coefficient matrix of the linear equation for $\Pi$ has norm at most $2C_\Gamma|V|\le1/2$.

(b) For all $\xi,\zeta,\zeta'$, $\eta(\Gamma^J(u)(\xi,\zeta),\zeta')=u^{-1}\bigl(\zeta^0\,\vec\xi^{\,\tp}J\vec\zeta\,'-\zeta'^0\,\vec\xi^{\,\tp}J\vec\zeta\bigr)$, which is antisymmetric in $\zeta,\zeta'$. So $\eta(\Pi\zeta,\Pi\zeta')$ has derivative zero. The functions $\xi$ and $\Pi V$ solve the same linear equation $\zeta'=-\Gamma^J(u)(\xi,\zeta)$ with the same initial value. If $\xi^0$ vanished somewhere, then $|\vec\xi|^2=\eta(\xi,\xi)\le0$ there, so $\xi=0$.

(c) By \eqref{eq:modelgeo}, $(u^{p_i}\xi^i)'=p_iu^{p_i-1}\xi^0\xi^i-u^{p_i}u^{-1}\xi^0p_i\xi^i=0$.

(d) follows from \eqref{eq:model} and from the identity
\[
\Gamma^{OJO^{\tp}}(u)(\hat O\xi,\hat O\zeta)=\hat O\,\Gamma^J(u)(\xi,\zeta).\qedhere
\]
\end{proof}

\begin{lemma}[Comparison]\label{lem:compare}
There is a constant $C$ with the following property. Let $A=(s,x_A)$ be a base point, $J_0$ a symmetric matrix with $\|J_0\|\le M_\kappa$, and $V,\bar V\in\R^{1+n}$ with $|V|,|\bar V|\le r_1$. Let $\xi,\Pi,u$ be the velocity components, the parallel transport matrix and the time $u=t/s$ along the geodesic $G_V$ of $M$, as in \textup{(E1)}, and $\bar R(z)$ the curvature array of \textup{(E2)}; let $(\xb,\Pb,\ub)$ be the solution of the model system with matrix $J_0$ and initial vector $\bar V$. Then for $0\le z\le1$
\[
|\xi-\xb|+\|\Pi-\Pb\|+|u-\ub|+\bigl|\bar R-\Pb^*\bigl(\ub^{-2}\cP(J_0)\bigr)\bigr|\ \le\ C\bigl(|V-\bar V|+\rho(s)+|J_A-J_0|\bigr).
\]
\end{lemma}

\begin{proof}
By \eqref{eq:conn}, the connection coefficients of the frame $f=s\,e$ are $s\,a_I$, $s\,k_{IJ}$, $s\,\gamma_{IJL}$ or zero, in the places given there. On $\cZ(A)$ we have $s/2\le t\le3s/2$, hence $\vp(t)\le\vp(2s)$, and $d_{\rm ref}(x,x_A)\le\delta(s)$ with $x$ and $x_A$ in the same set $K_a$. So by \eqref{eq:lapse} to \eqref{eq:gamma}, $|s\,a_I|\le4\vp(2s)$, $|s\,\gamma_{IJL}|\le2\vp(2s)$ and
\[
\bigl|s\,k_{IJ}-u^{-1}(J_A)_{IJ}\bigr|=u^{-1}\bigl|t\,k_{IJ}-\kappa_{IJ}(x)+\kappa_{IJ}(x)-\kappa_{IJ}(x_A)\bigr|\le2\rho(s).
\]
Thus $|\Gamma-\Gamma^{J_0}(u)|\le C(\rho(s)+|J_A-J_0|)$ on $\cZ(A)$, where $\Gamma$ is the array of the connection coefficients of $f$; and $|\alpha^{-1}-1|\le2\vp(2s)$. By (E1) the triple $y=(\xi,\Pi,u)$ satisfies $y'=\mathcal F(y)+\mathsf e$, where $\mathcal F$ is the right-hand side of the model system with matrix $J_0$ and $|\mathsf e|\le C(\rho(s)+|J_A-J_0|)$, because $|\xi|\le1/8$ and $\|\Pi\|\le2$. Both $y$ and $\bar y=(\xb,\Pb,\ub)$ take their values in the convex set $|\xi|\le1$, $\|\Pi\|\le2$, $1/2\le u\le3/2$ (by (E1), which gives $|u-1|\le1/2$ since $G_V$ lies in $\cZ(A)$, and by Lemma~\ref{lem:modelsys}), on which $\mathcal F$ is Lipschitz with a constant that depends only on $n$ and $M_\kappa$. Gronwall's inequality gives the bound for the first three terms. For the last, $\bar R(z)=\Pi(z)^*R^{(s)}$ at the point $G_V(z)$ of $\cZ(A)$; use \eqref{eq:curv}, and that $(\Pi,u,J)\mapsto\Pi^*(u^{-2}\cP(J))$ is Lipschitz on bounded sets with $u\ge1/2$.
\end{proof}

\subsection{Convergent sequences}\label{sec:conv-seq}

We fix, once and for all, a number $\lambda_1\in(0,\lambda_0]$, depending only on $n$, $M_\kappa$ and $r_0$, such that
\begin{equation}\label{eq:lambda1}
6\lambda_1\le H_0,\qquad36\,C_1\lambda_1^2\le\tfrac1{16},\qquad36\,C_3\lambda_1^2\le1,
\end{equation}
where $C_3$ is the constant of \eqref{eq:C3} below.

\begin{definition}\label{def:seq}
Let $0<\lambda\le\lambda_1$. A \emph{$\lambda$-sequence} is a sequence of pairs $(A_k,P_k)$, where $A_k=(s_k,x_k)$ are base points with $s_k\le s_*$ and $s_k\to0$, and $P_k\in M$ with $A_k\ll P_k$ and $t(P_k)=(1+\lambda)s_k$. For each $k$ let $W_k=\log_{A_k}P_k=H_k(1,v_k)$, $D_k$, $\Lambda_k$, $F_k$ and $K_k$ be the objects of Section~\ref{sec:tools} for $A_k$ and $P_k$, and let $\fL_k:\fA\to\fA$ be the linear map $\fL_k\rho=D_k^2\Lambda_k^*\rho$. The sequence is \emph{convergent} if all $A_k$ use the same patch $a$, and $x_k\to x_0$ in $N$, $H_k\to\Hb$, $v_k\to\vb$ and $\fL_k\to\fL$ for some $x_0$, $\Hb$, $\vb$ and $\fL$. Then we put
\[
J_0=\kappa(x_0)\ \text{(in the frame of the patch $a$)},\qquad\Wb=\Hb\,(1,\vb),
\]
and call the solution $(\xb,\Pb,\ub)$ of the model system with matrix $J_0$ and initial vector $\Wb$ the \emph{limiting geodesic}. The limit is \emph{null} if $|\vb|=1$ and \emph{timelike} if $|\vb|<1$.
\end{definition}

By (E4), $|W_k|\le6\lambda$ and $\lambda=t(P_k)/s_k-1\le4|W_k|\le4\sqrt2H_k$, so that
\begin{equation}\label{eq:Hbounds}
\lambda/6\le H_k\le6\lambda\le H_0 .
\end{equation}
Hence (F1) to (F4) hold for every $k$, with $\|K_k-\eta\|\le1/16$ by \eqref{eq:lambda1}, and $\Hb\ge\lambda/6$. By \eqref{eq:boostbound}, $\|\fL_k\|\le4D_k^2\gamma_{v_k}^2=4H_k^2$. There are finitely many patches, $N$ is compact, and the numbers $H_k$, the vectors $v_k$ and the maps $\fL_k$ are bounded; so \emph{every $\lambda$-sequence has a convergent subsequence.} The points $x_k$ lie in the closed set $K_a$, so $x_0\in K_a\subset U_a$, and $J_{A_k}=\kappa(x_k)\to J_0$. The eigenvalues of $J_0$ are the Kasner exponents at $x_0$. The matrices $D_k\Lambda_k=H_k\,\gamma_{v_k}^{-1}\Lambda_{v_k}$ converge, because by \eqref{eq:boost} the matrix $\gamma_v^{-1}\Lambda_v$ extends continuously to $|v|\le1$; we write $\mathsf N=\lim D_k\Lambda_k$. Then $\|\mathsf N\|\le2\Hb$ and $\mathsf NE_0=\Wb$. Note that $\eta(\Wb,\Wb)=-\Hb^2(1-|\vb|^2)\le0$ and $\Wb^0>0$, so by Lemma~\ref{lem:modelsys}(b) the limiting geodesic has $\xb^0>0$: the function $\ub$ is strictly increasing, and $\xb$ is null if the limit is null and timelike otherwise.

For $\rho\in\fA$ and $Y\in\R^{1+n}$ let $\cA_\rho(Y)$ be the linear map of $\R^{1+n}$ with
\[
\eta\bigl(\cA_\rho(Y)j,w\bigr)=\rho(j,Y,Y,w)\qquad\text{for all }j,w .
\]
Its norm is at most $c_n|\rho||Y|^2$ with a constant $c_n$. Put
\begin{equation}\label{eq:C3}
C_3=100\,c_n\,C_R,
\end{equation}
where $C_R$ is the bound for $|\bar R|$ in (E2).

\begin{lemma}[The limit of the charts]\label{lem:limitchart}
Let $(A_k,P_k)$ be a convergent $\lambda$-sequence.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $t\bigl(F_k(zE_0)\bigr)/s_k\to\ub(z)$ uniformly in $z\in[0,1]$. In particular $\ub(1)=1+\lambda$.
\item The metrics $K_k$ converge uniformly on $\BB$ to a continuous map $K_\infty$ from $\BB$ to the symmetric bilinear forms, with $K_\infty(0)=\eta$ and $\|K_\infty-\eta\|\le1/16$.
\item Let $\cC(z)=\fL\bigl(\Pb(z)^*(\ub(z)^{-2}\cP(J_0))\bigr)\in\fA$ and let $\mathsf A(z)$ be the $n\times n$ matrix with the entries $\mathsf A(z)_{il}=\cC(z)(\epsilon_l,E_0,E_0,\epsilon_i)$, for $z\in[0,1]$. Then $\mathsf A$ is continuous and symmetric, and the solution $\mathsf M$ of
\[
\mathsf M''=-\mathsf A\,\mathsf M,\qquad\mathsf M(0)=0,\quad\mathsf M'(0)=I
\]
satisfies $K_\infty(zE_0)(\epsilon_i,\epsilon_l)=z^{-2}\bigl(\mathsf M(z)^{\tp}\mathsf M(z)\bigr)_{il}$ for $0<z\le1$ and $i,l\ge1$.
\item For vectors $X=(0,\vec x)$, $X'=(0,\vec x\,')$, with $\cC(z)$ as in \textup{(c)}:
if $|\vb|<1$, then
\[
\cC(z)(X,E_0,E_0,X')=\ub(z)^{-2}\,\cP(J_0)\bigl(\Pb(z)\Lambda_{\vb}X,\ \xb(z),\ \xb(z),\ \Pb(z)\Lambda_{\vb}X'\bigr);
\]
and if $|\vb|=1$ and $\vec x\cdot\vb=\vec x\,'\cdot\vb=0$, then
\[
\cC(z)(X,E_0,E_0,X')=\ub(z)^{-2}\,\cP(J_0)\bigl(\Pb(z)X,\ \xb(z),\ \xb(z),\ \Pb(z)X'\bigr).
\]
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{The Jacobi equation in the rest frame.} Fix $k$, drop the index, and let $Y\in\BB$, $V=D\Lambda Y$; then $|V|\le2H|Y|<10H_0<r_0\le r_1$. Let $\bar R(z;V)$ be the array of (E2) along $G_V$ and
\[
\cC_k(z;Y)=\fL_k\,\bar R(z;D\Lambda Y)=D^2\Lambda^*\bar R(z;V).
\]
For $U\in\R^{1+n}$ let $\tilde\jmath$ be the solution of \eqref{eq:jacobi} with $\tilde\jmath\,'(0)=D\Lambda U$, and $j=(D\Lambda)^{-1}\tilde\jmath$. Since $\Lambda$ preserves $\eta$, for every $w$
\[
\eta(j'',w)=D^{-1}\eta(\tilde\jmath\,'',\Lambda w)=-D^{-1}\bar R(D\Lambda j,D\Lambda Y,D\Lambda Y,\Lambda w)=-\cC_k(z;Y)(j,Y,Y,w),
\]
that is,
\begin{equation}\label{eq:jac2}
j''=-\cA_{\cC_k(z;Y)}(Y)\,j,\qquad j(0)=0,\quad j'(0)=U .
\end{equation}
We write $j=j^k_U(z;Y)$. By (E2), $\dd F_Y(U)=\dd\Phi_A|_V(D\Lambda U)=\sum_c\tilde\jmath^{\,c}(1)\bar E_c(1)$; the frame $\bar E$ is orthonormal for $g_s$; so
\begin{equation}\label{eq:Kj}
K_k(Y)(U,U')=D^{-2}\eta\bigl(\tilde\jmath_U(1),\tilde\jmath_{U'}(1)\bigr)=\eta\bigl(j^k_U(1;Y),j^k_{U'}(1;Y)\bigr).
\end{equation}
By \eqref{eq:boostbound}, (E2) and \eqref{eq:Hbounds}, $|\cC_k|\le4H^2C_R$, so $\|\cA_{\cC_k(z;Y)}(Y)\|\le c_n\cdot4H^2C_R\cdot25\le36\,C_3\lambda^2\le1$ by \eqref{eq:lambda1}.

\emph{A stability estimate.} Let $\cA,\hat\cA$ be continuous functions on $[0,1]$ with values in the linear maps of $\R^{1+n}$, of norm at most $1$, and let $j,\hat\jmath$ solve $j''=-\cA j$, $\hat\jmath\,''=-\hat\cA\hat\jmath$ with $j(0)=\hat\jmath(0)=0$, $j'(0)=\hat\jmath\,'(0)=U$. From $j(z)=zU-\int_0^z(z-z')\cA(z')j(z')\,\dd z'$ we get $\sup|j|\le|U|+\frac12\sup|j|$, so $\sup|j|\le2|U|$. The difference satisfies $\sup|j-\hat\jmath|\le\frac12\sup|j-\hat\jmath|+\frac12\sup\|\cA-\hat\cA\|\cdot2|U|$, so
\begin{equation}\label{eq:stab}
\sup_z|j-\hat\jmath|\le2\,|U|\,\sup_z\|\cA-\hat\cA\|.
\end{equation}

\emph{Convergence.} For $Y\in\overline{\BB}$ let $(\xb_Y,\Pb_Y,\ub_Y)$ be the solution of the model system with matrix $J_0$ and initial vector $\mathsf NY$ (note $|\mathsf NY|\le10\Hb\le r_1$), and
\[
\bar R_\infty(z;Y)=\Pb_Y(z)^*\bigl(\ub_Y(z)^{-2}\cP(J_0)\bigr),\qquad\cC_\infty(z;Y)=\fL\,\bar R_\infty(z;Y).
\]
These are continuous functions of $(z,Y)\in[0,1]\times\overline{\BB}$, since solutions of ordinary differential equations depend continuously on the initial values. For $Y=E_0$ we have $\mathsf NE_0=\Wb$, so $(\xb_{E_0},\Pb_{E_0},\ub_{E_0})$ is the limiting geodesic and $\cC_\infty(z;E_0)=\cC(z)$. By Lemma~\ref{lem:compare}, with $V=D_k\Lambda_kY$ and $\bar V=\mathsf NY$,
\[
\sup_{z,Y}\bigl|\bar R(z;D_k\Lambda_kY)-\bar R_\infty(z;Y)\bigr|\le C\bigl(5\|D_k\Lambda_k-\mathsf N\|+\rho(s_k)+|J_{A_k}-J_0|\bigr)\ \longrightarrow\ 0 .
\]
Since $\|\fL_k\|\le4H_k^2$ and $\fL_k\to\fL$, it follows that $\cC_k\to\cC_\infty$ uniformly on $[0,1]\times\BB$. Hence $\cA_{\cC_k(z;Y)}(Y)\to\cA_{\cC_\infty(z;Y)}(Y)$ uniformly, the limit has norm at most $1$, and by \eqref{eq:stab} the solutions $j^k_U(z;Y)$ of \eqref{eq:jac2} converge, uniformly in $z\in[0,1]$, $Y\in\BB$ and $|U|\le1$, to the solution $j^\infty_U(z;Y)$ of the same problem with $\cC_\infty$. By \eqref{eq:Kj}, $K_k\to K_\infty$ uniformly on $\BB$, where
\[
K_\infty(Y)(U,U')=\eta\bigl(j^\infty_U(1;Y),j^\infty_{U'}(1;Y)\bigr).
\]
This is continuous in $Y$, by \eqref{eq:stab} and the uniform continuity of $\cC_\infty$. For $Y=0$ the coefficient in \eqref{eq:jac2} vanishes, so $K_\infty(0)=\eta$; and $\|K_\infty-\eta\|\le1/16$ as a limit. This proves (b). Statement (a) is Lemma~\ref{lem:compare} for $V=W_k=D_k\Lambda_kE_0$ and $\bar V=\Wb$, since $F_k(zE_0)=G_{W_k}(z)$; and $t(F_k(E_0))=t(P_k)=(1+\lambda)s_k$.

\emph{Proof of} (c). Let $0<z\le1$. The geodesics satisfy $G_{zV}(\tau)=G_V(z\tau)$, with the same parallel frame, so $\bar R(\tau;zV)=\bar R(z\tau;V)$ and $\cA_{\cC_k(\tau;zY)}(zY)=z^2\cA_{\cC_k(z\tau;Y)}(Y)$. Therefore $\tau\mapsto z^{-1}j^k_U(z\tau;Y)$ solves \eqref{eq:jac2} for the point $zY$, and \eqref{eq:Kj} gives
\[
K_k(zY)(U,U')=z^{-2}\,\eta\bigl(j^k_U(z;Y),j^k_{U'}(z;Y)\bigr),
\]
and in the limit the same identity for $K_\infty$ and $j^\infty$. Now let $Y=E_0$ and write $j=j^\infty_U(\cdot\,;E_0)$ with $U=(0,\vec u)$. The equation is $\eta(j'',w)=-\cC(z)(j,E_0,E_0,w)$. For $w=E_0$ the right-hand side vanishes, so $(j^0)''=0$ and $j^0=0$. For $w=\epsilon_i$ it gives $(j^i)''=-\sum_l\cC(z)(\epsilon_l,E_0,E_0,\epsilon_i)\,j^l=-(\mathsf A\vec\jmath\,)^i$. So the columns of $\mathsf M$ are the spatial parts of $j^\infty_{\epsilon_1},\dots,j^\infty_{\epsilon_n}$, and the formula for $K_\infty(zE_0)$ follows. Each $\cC_k(z;Y)$ is the pull-back by a linear map of the array of components of a curvature tensor, hence an algebraic curvature tensor; so is the limit $\cC(z)$; and $\cC(\epsilon_l,E_0,E_0,\epsilon_i)=\cC(E_0,\epsilon_i,\epsilon_l,E_0)=\cC(\epsilon_i,E_0,E_0,\epsilon_l)$. Thus $\mathsf A$ is symmetric; it is continuous because $\cC$ is.

\emph{Proof of} (d). Since $D_k\Lambda_kE_0=W_k$,
\[
\cC_k(z;E_0)(X,E_0,E_0,X')=\bar R(z;W_k)\bigl(\Lambda_kX,W_k,W_k,\Lambda_kX'\bigr).
\]
The left-hand side tends to $\cC(z)(X,E_0,E_0,X')$. On the right,
\[
\bar R(z;W_k)\ \longrightarrow\ \bar R_\infty(z;E_0)=\Pb(z)^*\bigl(\ub(z)^{-2}\cP(J_0)\bigr),
\]
and $W_k\to\Wb$ with $\Pb(z)\Wb=\xb(z)$ by Lemma~\ref{lem:modelsys}(b). If $|\vb|<1$, then $\Lambda_k\to\Lambda_{\vb}$ and the first formula follows. Let $|\vb|=1$ and $\vec x\cdot\vb=\vec x\,'\cdot\vb=0$. For large $k$ we have $v_k\neq0$; let $\omega_k=v_k/|v_k|$, $X_k=(0,\vec x-(\vec x\cdot\omega_k)\omega_k)$ and $X'_k$ likewise. Then $\Lambda_kX_k=X_k$, $X_k\to X$, $X'_k\to X'$, and
\[
\cC_k(z;E_0)(X_k,E_0,E_0,X'_k)=\bar R(z;W_k)(X_k,W_k,W_k,X'_k)\ \longrightarrow\ \bar R_\infty(z;E_0)(X,\Wb,\Wb,X').
\]
Since the forms $\cC_k(z;E_0)$ are bounded and converge to $\cC(z)$, the left-hand side tends to $\cC(z)(X,E_0,E_0,X')$.
\end{proof}

\section{Rigidity}\label{sec:rigid}

In this section a $C^0$-extension and a past witness $\tilde\gamma$ with label $x_0$ are fixed, as at the end of Section~\ref{sec:tools}, and $0<\lambda\le\lambda_1$. For small $s>0$ let
\[
A_s=\beta(a(s)),\qquad Q_s=\beta\bigl(a((1+\lambda)s)\bigr)
\]
be the points of the witness at the times $s$ and $(1+\lambda)s$, see \eqref{eq:adef}. For small $s$ the pair $(A_s,Q_s)$ is admissible, and $A_s$ is a base point with $s<s_*$ whose spatial part tends to $x_0$ as $s\to0$. A \emph{witness sequence} is a $\lambda$-sequence of the form $(A_{s_k},Q_{s_k})$ with $s_k\to0$; if it is convergent in the sense of Definition~\ref{def:seq}, its point $x_0$ is the label of $\tilde\gamma$. Every sequence $s_k\to0$ has a subsequence whose witness sequence is convergent.

Let
\[
\Omega=\bigl\{Y\in\R^{1+n}:\ 0<Y^0<1,\ \ |\vec Y|<\tfrac12\min(Y^0,1-Y^0)\bigr\},
\]
an open convex subset of $B_2$ that contains the points $zE_0$, $0<z<1$, and is mapped into itself by the multiplications with numbers $r\in(0,1)$.

\begin{lemma}\label{lem:inside}
Let $(A,Q)=(A_s,Q_s)$ with $s$ small, let $F$, $K$, $D$ be the objects of Section~\ref{sec:tools} for $A$ and $P=Q$, and for $Y,Y'\in\BB$ let $\tau_K(Y,Y')$ be the supremum of the $K$-lengths of the $K$-upward paths in $\BB$ from $Y$ to $Y'$, or $0$ if there is none.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Every timelike path in $M$ from $A$ to $Q$ is the image under $F$ of a $K$-upward path from $0$ to $E_0$ that lies in $\overline B_2$. Hence $I(A,Q)\subset F(\overline B_2)$.
\item If $Y,Y'\in\BB$ and $F(Y),F(Y')\in I(A,Q)\cup\{A,Q\}$, then $T\bigl(F(Y),F(Y')\bigr)=sD\,\tau_K(Y,Y')$.
\item $F(\Omega)\subset I(A,Q)$.
\item For $Y\in\Omega\cup\{E_0\}$ and $0<r<1$: $\tau_K(0,Y)=\sqrt{-\eta(Y,Y)}$ and $\tau_K(rY,Y)=(1-r)\sqrt{-\eta(Y,Y)}$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $c$ be a timelike path from $A$ to $Q$ and $(c_\theta)$ the family of (E5), and let $\mathcal I$ be the set of $\theta\in[0,1]$ with $c_\theta([0,1])\subset F(\BB)$. It is open, because $F(\BB)$ is open, and it contains $1$, because $c_1(\tau)=\Phi_A(\tau W)=F(\tau E_0)$. For $\theta\in\mathcal I$ the path $F^{-1}\circ c_\theta$ runs from $0$ to $E_0$ and is $K$-upward by (F4). By (F2) and \eqref{eq:cone}, with $L\le6/5$, along it $Y^0$ increases from $0$ to $1$ and $|\vec Y|\le\frac65\min(Y^0,1-Y^0)$; so it lies in $\overline B_2$. Hence $c_\theta([0,1])\subset F(\overline B_2)$, a compact set, and $\mathcal I$ is closed. So $0\in\mathcal I$.

(b) A timelike path in $M$ from $F(Y)$ to $F(Y')$ is part of a timelike path from $A$ to $Q$, so by (a) and (F4) it is the image of a $K$-upward path in $\BB$ from $Y$ to $Y'$. Conversely the image of such a path is a timelike path in $M$. Lengths correspond with the factor $sD$.

(c) For $Y\in\Omega$ the straight segments from $0$ to $Y$ and from $Y$ to $E_0$ lie in $\BB$, and their tangents $Y$ and $E_0-Y$ have spatial parts shorter than half their time parts. By (F2) and \eqref{eq:cone} they are $K$-upward, and by (F4) they are mapped to timelike paths.

(d) Let $Y\in\Omega\cup\{E_0\}$. Then $A\ll F(Y)$, and $t(F(Y))\le t(Q)=(1+\lambda)s$ because $F(Y)\ll Q$ or $F(Y)=Q$ by (c), and $\log_AF(Y)=D\Lambda Y$ because $|D\Lambda Y|<r_0$. By (E4) and (b), $sD\,\tau_K(0,Y)=T(A,F(Y))=s\sqrt{-\eta(D\Lambda Y,D\Lambda Y)}=sD\sqrt{-\eta(Y,Y)}$. The same holds for $rY$. The radial segment from $rY$ to $Y$ is $K$-upward by (F3) and \eqref{eq:cone}, and by (F3) its $K$-length is $(1-r)\sqrt{-\eta(Y,Y)}$; so $\tau_K(rY,Y)$ is at least this number. It is at most this number because $\tau_K(0,rY)+\tau_K(rY,Y)\le\tau_K(0,Y)$.
\end{proof}

\begin{proposition}[Rigidity]\label{prop:rigid}
Let $(A_{s_k},Q_{s_k})$ be a convergent witness sequence and $K_\infty$ the limit of Lemma~\ref{lem:limitchart}. Then $K_\infty(Y)=\eta$ for every $Y$ in the closure of $\Omega$. In particular $K_\infty(zE_0)=\eta$ for $0\le z\le1$.
\end{proposition}

\begin{proof}
Write $A_k,Q_k,F_k,K_k,D_k$ for the objects with index $s_k$, $\tau_k=\tau_{K_k}$, and $\mathsf Z_k$, $\Delta_k$ as in Section~\ref{sec:sep}. By Lemma~\ref{lem:inside}(b) with $Y=0$, $Y'=E_0$ and by (E4), $T(A_k,Q_k)=s_kD_k$, so $s_kD_k/\Delta_k\to1$ by Corollary~\ref{cor:sep}. Let $\Omega_\Q=\Omega\cap\Q^{1+n}$ and $\Omega^+=\Omega_\Q\cup\{0,E_0\}$. By Lemma~\ref{lem:inside}(c) the points $\mathsf Z_k(F_k(Y))$, $Y\in\Omega_\Q$, are defined and lie in $[0,1]\times\overline B_2$. Passing to a subsequence, which does not change $K_\infty$, we may assume that
\[
\mathsf Z_k\bigl(F_k(Y)\bigr)\ \longrightarrow\ Z_*(Y)\qquad\text{for every }Y\in\Omega_\Q ;
\]
and we put $Z_*(0)=0$, $Z_*(E_0)=E_0$, which are the values of $\mathsf Z_k(F_k(\cdot))$ at these points. By Lemma~\ref{lem:inside}(b) and Corollary~\ref{cor:sep},
\begin{equation}\label{eq:taulim}
\lim_{k\to\infty}\tau_k(Y,Y')=d_0\bigl(Z_*(Y')-Z_*(Y)\bigr)\qquad(Y,Y'\in\Omega^+).
\end{equation}

\emph{Step 1: $Z_*$ is homogeneous.} Let $Y\in\Omega_\Q\cup\{E_0\}$ and $r\in(0,1)\cap\Q$. By Lemma~\ref{lem:inside}(d) and \eqref{eq:taulim}, with $\mu=\sqrt{-\eta(Y,Y)}>0$,
\[
d_0(Z_*(Y))=\mu,\qquad d_0(Z_*(rY))=r\mu,\qquad d_0\bigl(Z_*(Y)-Z_*(rY)\bigr)=(1-r)\mu .
\]
So $Z_*(rY)$ and $Z_*(Y)-Z_*(rY)$ are future-directed timelike vectors of Minkowski space whose lengths add up to the length of their sum. Equality in the reverse triangle inequality holds only for parallel vectors. Hence $Z_*(rY)=rZ_*(Y)$; and $\eta(Z_*(Y),Z_*(Y))=\eta(Y,Y)$.

\emph{Step 2: $Z_*$ preserves the separation of timelike related points.} Let $Y,Y'\in\Omega_\Q$ with $Y'-Y=(l,y)$, $l>|y|$. We claim that
\begin{equation}\label{eq:step2}
d_0\bigl(Z_*(Y')-Z_*(Y)\bigr)=\sqrt{l^2-|y|^2}.
\end{equation}
Let $r\in(0,1)\cap\Q$ and $e_{k,r}=\sup\{\|K_k(\hat Y)-\eta\|:|\hat Y|\le3r\}\le1/16$, $L=L_{e_{k,r}}$. A $K_k$-upward path from $rY$ to $rY'$ can be parametrised by $Y^0\in[rY^0,rY'^0]\subset[0,r]$ with spatial velocity of norm less than $6/5$, so it stays in the ball $|\hat Y|\le3r$. As in the proof of Lemma~\ref{lem:sep}, now for the metric $K_k$ on that ball,
\begin{align*}
\tau_k(rY,rY')&\le r\sqrt{(1+e_{k,r})\bigl(l^2-|y|^2/L^2\bigr)},\\
\tau_k(rY,rY')&\ge r\sqrt{(1-e_{k,r})\bigl(l^2-L^2|y|^2\bigr)}\qquad\text{if }l>L|y| ,
\end{align*}
the second because the straight segment from $rY$ to $rY'$ lies in $\Omega$ and is $K_k$-upward. By \eqref{eq:taulim} and Step~1, $\tau_k(rY,rY')\to r\,d_0(Z_*(Y')-Z_*(Y))$ as $k\to\infty$. On the other hand $\limsup_ke_{k,r}\le e_r:=\sup\{\|K_\infty(\hat Y)-\eta\|:|\hat Y|\le3r\}$ by uniform convergence, and $e_r\to0$ as $r\to0$ because $K_\infty$ is continuous with $K_\infty(0)=\eta$. Dividing by $r$ and letting first $k\to\infty$ and then $r\to0$ gives \eqref{eq:step2}. So the limit map $Z_*$ preserves the Minkowski separation of any two timelike related points of $\Omega_\Q$. 

\emph{Step 3: the metric.} Let $Y\in\Omega_\Q$, and let $U\in\Q^{1+n}$ with $U^0>0$ and $|\vec U|<U^0/4$. Put $\mathsf k=K_\infty(Y)$, a constant symmetric form with $\|\mathsf k-\eta\|\le1/16$. For small rational $h>0$ the point $Y+hU$ lies in $\Omega_\Q$, and by \eqref{eq:taulim} and \eqref{eq:step2}
\[
\lim_{k\to\infty}\tau_k(Y,Y+hU)=d_0\bigl(Z_*(Y+hU)-Z_*(Y)\bigr)=h\sqrt{-\eta(U,U)} .
\]
A $K_k$-upward path from $Y$ to $Y+hU$ stays in the ball $\mathcal B_h$ of radius $3hU^0$ about $Y$, which lies in $\BB$. Let $\varepsilon_{k,h}=\sup\{\|K_k(\hat Y)-\mathsf k\|:\hat Y\in\mathcal B_h\}$ and suppose $\varepsilon_{k,h}\le1/16$. The forms $\mathsf k^\pm=\mathsf k\pm\varepsilon_{k,h}\,\delta$, where $\delta$ is the Euclidean inner product, are constant and within $1/8$ of $\eta$, and $-\mathsf k^+(X,X)\le-K_k(\hat Y)(X,X)\le-\mathsf k^-(X,X)$ for $\hat Y\in\mathcal B_h$ and all $X$. So every $K_k$-upward path $c$ from $Y$ to $Y+hU$ is timelike for the constant form $\mathsf k^-$ with tangents in one component of its cone, and its $K_k$-length is at most its $\mathsf k^-$-length, which is at most $\sqrt{-\mathsf k^-(hU,hU)}$, because in a vector space with a constant Lorentzian form a straight segment is the longest timelike curve between its end points. And the straight segment from $Y$ to $Y+hU$, which is $K_k$-upward by \eqref{eq:cone}, has $K_k$-length at least $\sqrt{\max(0,-\mathsf k^+(hU,hU))}$. Therefore
\[
-\mathsf k(U,U)-\varepsilon_{k,h}|U|^2\ \le\ h^{-2}\tau_k(Y,Y+hU)^2\ \le\ -\mathsf k(U,U)+\varepsilon_{k,h}|U|^2 .
\]
Let $k\to\infty$; then $\limsup_k\varepsilon_{k,h}$ is at most the oscillation of $K_\infty$ on $\mathcal B_h$ about its value at the centre, which tends to $0$ as $h\to0$. We get $\mathsf k(U,U)=\eta(U,U)$ for all rational $U$ in an open cone, hence $\mathsf k=\eta$. So $K_\infty=\eta$ on $\Omega_\Q$, and on the closure of $\Omega$ by continuity.
\end{proof}

\section{The tidal condition}\label{sec:tidal}

\begin{proposition}\label{prop:tidal}
Let $(A_{s_k},Q_{s_k})$ be a convergent witness sequence with limiting geodesic $(\xb,\Pb,\ub)$ and matrix $J_0=\kappa(x_0)$. Then for every $z\in[0,1]$
\begin{equation}\label{eq:tidal}
\cP(J_0)\bigl(X,\xb(z),\xb(z),X'\bigr)=0\qquad\text{for all }X,X'\in\R^{1+n}\text{ with }\eta(X,\xb(z))=\eta(X',\xb(z))=0 .
\end{equation}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:rigid} and Lemma~\ref{lem:limitchart}(c), $\mathsf M^{\tp}\mathsf M=z^2I$ on $[0,1]$. Since $\mathsf A$ is symmetric, $(\mathsf M^{\tp}\mathsf M'-\mathsf M'^{\tp}\mathsf M)'=-\mathsf M^{\tp}\mathsf A\mathsf M+\mathsf M^{\tp}\mathsf A^{\tp}\mathsf M=0$, and this matrix vanishes at $z=0$; so $\mathsf M^{\tp}\mathsf M'$ is symmetric. Differentiating $\mathsf M^{\tp}\mathsf M=z^2I$ gives $\mathsf M^{\tp}\mathsf M'=zI$. For $z>0$ the matrix $\mathsf M$ is invertible with $\mathsf M^{\tp}=z^2\mathsf M^{-1}$, hence $\mathsf M'=z^{-1}\mathsf M$, that is, $(z^{-1}\mathsf M)'=0$. With $\mathsf M'(0)=I$ we get $\mathsf M(z)=zI$, so $\mathsf M''=0$ and $\mathsf A(z)=0$ for $0<z\le1$, and for $z=0$ by continuity. We differentiated the Jacobi matrix $\mathsf M$ using its ordinary differential equation. No derivatives of the limit metric were needed.

Now $\mathsf A(z)=0$ means $\cC(z)(X,E_0,E_0,X')=0$ for all $X=(0,\vec x)$, $X'=(0,\vec x\,')$. We use Lemma~\ref{lem:limitchart}(d) and the facts that $\Pb(z)$ preserves $\eta$ and $\Pb(z)\Wb=\xb(z)$. If the limit is timelike, the vectors $\Lambda_{\vb}X$ fill the $\eta$-orthogonal complement of $\Lambda_{\vb}E_0$, which is that of $\Wb$, and the vectors $\Pb(z)\Lambda_{\vb}X$ fill the orthogonal complement of $\xb(z)$; this is \eqref{eq:tidal}. If the limit is null, let $S=\{(0,\vec x):\vec x\cdot\vb=0\}$. Then $S$ is orthogonal to $\Wb$ and $S\oplus\R\Wb$ is the orthogonal complement of $\Wb$; so $\Pb(z)S\oplus\R\,\xb(z)$ is the orthogonal complement of $\xb(z)$, and $\cP(J_0)(X,\xb,\xb,X')=0$ for $X,X'\in\Pb(z)S$. By the antisymmetries of $\cP(J_0)$ this expression does not change when multiples of $\xb$ are added to $X$ and $X'$. This gives \eqref{eq:tidal}.
\end{proof}

\section{The algebra of the tidal condition}\label{sec:alg}

For a symmetric $n\times n$ matrix $J$ and $w\in\R^n$ let
\[
B_J(w)=J-J^2+(w^{\tp}Jw)\,J-(Jw)(Jw)^{\tp}.
\]

\begin{lemma}\label{lem:alg}
Let $J$ be a symmetric $n\times n$ matrix with eigenvalues $p_1\le\dots\le p_n<1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item For $w,x,x'\in\R^n$ and $k=(1,w)$: $\ \cP(J)\bigl((0,x),k,k,(0,x')\bigr)=x^{\tp}B_J(w)\,x'$.
\item Let $\xi=\xi^0(1,w)$ with $\xi^0\neq0$ and $|w|\le1$. Then
\[
\cP(J)(X,\xi,\xi,X')=0\quad\text{for all }X,X'\text{ with }\eta(X,\xi)=\eta(X',\xi)=0
\]
if and only if $y^{\tp}B_J(w)\,y'=0$ for all $y,y'$ in the range of $I-ww^{\tp}$. This range is $\R^n$ if $|w|<1$, and the orthogonal complement $w^\perp$ of $w$ if $|w|=1$.
\item If $|w|\le1$ and $B_J(w)=0$, then $J=0$.
\item If $|w|=1$, the trace of the quadratic form $y\mapsto y^{\tp}B_J(w)y$ on $w^\perp$ is
\[
\tr B_J(w)-w^{\tp}B_J(w)w=S_1-S_2-(1-S_1)\,w^{\tp}Jw\ \ge\ \nf(J),
\]
where $S_1=\sum_ip_i$ and $S_2=\sum_ip_i^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write $k=E_0+(0,w)$ and expand. By \eqref{eq:model} and the symmetries of an algebraic curvature tensor, the components of $\cP(J)$ with exactly one index $0$ vanish, $\cP(J)((0,x),E_0,E_0,(0,x'))=x^{\tp}(J-J^2)x'$, and
\begin{align*}
\cP(J)\bigl((0,x),(0,w),(0,w),(0,x')\bigr)&=\sum\bigl(J_{lm}J_{ij}-J_{im}J_{lj}\bigr)x^iw^lw^mx'^j\\
&=(w^{\tp}Jw)(x^{\tp}Jx')-(x^{\tp}Jw)(w^{\tp}Jx').
\end{align*}

(b) The vectors orthogonal to $\xi$ are the vectors $X=(x\cdot w,x)$, $x\in\R^n$, and $X=(x\cdot w)\,k+(0,y)$ with $y=x-(x\cdot w)w=(I-ww^{\tp})x$. Adding multiples of $k$ to the first or the last argument does not change $\cP(J)(\,\cdot\,,k,k,\,\cdot\,)$. So $\cP(J)(X,\xi,\xi,X')=(\xi^0)^2\,y^{\tp}B_J(w)y'$ by (a). The matrix $I-ww^{\tp}$ is invertible if $|w|<1$ and is the orthogonal projection onto $w^\perp$ if $|w|=1$.

(c) Let $b_1,\dots,b_n$ be an orthonormal basis with $Jb_i=p_ib_i$, and $w=\sum_iw_ib_i$, so that $w^{\tp}Jw=\sum_jp_jw_j^2$. Then
\[
b_i^{\tp}B_J(w)\,b_i=p_i\Bigl(1-p_i+\sum_{j\ne i}p_jw_j^2\Bigr).
\]
If $p_1<0$, take $i=1$: since $\sum_{j\neq1}w_j^2\le1$ and $p_j\ge p_1$, the bracket is at least $1-p_1+p_1=1$, so the value is at most $p_1<0$. If $p_1\ge0$ and $p_n>0$, take $i=n$: the bracket is at least $1-p_n>0$, so the value is positive. In both cases $B_J(w)\neq0$. The remaining case is $p_1\ge0\ge p_n$, that is, $J=0$.

(d) We have $\tr B_J(w)=S_1-S_2+(w^{\tp}Jw)S_1-|Jw|^2$ and $w^{\tp}B_J(w)w=w^{\tp}Jw-|Jw|^2$ for $|w|=1$, which gives the formula. In the basis of (c), $\sum_iw_i^2=1$ and
\[
S_1-S_2-(1-S_1)\,w^{\tp}Jw=\sum_iw_i^2\bigl(S_1-S_2-(1-S_1)p_i\bigr)=\sum_iw_i^2\sum_{j\neq i}p_j(1+p_i-p_j)\ \ge\ \nf(J).\qedhere
\]
\end{proof}

A program in exact rational arithmetic, \texttt{anc/tidal\_check.py}, compares (a) with the direct contraction of \eqref{eq:model} and tests (c) and (d) on several thousand matrices and vectors; it found no discrepancy. It is a check of the algebra, not a part of the proof.

\section{A negative exponent}\label{sec:neg}

In this section a $C^0$-extension and a past witness $\tilde\gamma$ with label $x_0$ are fixed, $0<\lambda\le\lambda_1$, and witness sequences are formed with this $\lambda$ as in Section~\ref{sec:rigid}. We assume
\[
p_1(x_0)<0 .
\]

\begin{lemma}\label{lem:convex}
Let $(A_{s_k},Q_{s_k})$ be a convergent witness sequence with limiting geodesic $(\xb,\Pb,\ub)$. Then the limit is null, and $\ub''(z)>0$ for all $z\in[0,1]$.
\end{lemma}

\begin{proof}
The matrix $J_0=\kappa(x_0)$ has the eigenvalue $p_1(x_0)\ne0$. By Proposition~\ref{prop:tidal} at $z=0$, where $\xb(0)=\Wb=\Hb(1,\vb)$, and by Lemma~\ref{lem:alg}(b) and (c), the limit is not timelike. So $|\vb|=1$ and $\xb$ is null.

By Lemma~\ref{lem:modelsys}(d) we may assume that $J_0=\diag(p_1,\dots,p_n)$: replacing $J_0$, $\xb$, $\Pb$ by $OJ_0O^{\tp}$, $\hat O\xb$, $\hat O\Pb\hat O^{-1}$ with an orthogonal matrix $O$ changes neither $\ub$ nor the validity of \eqref{eq:tidal}, because $\hat O$ preserves $\eta$ and $\cP(OJ_0O^{\tp})(\hat OX,\hat O\xi,\hat O\xi,\hat OX')=\cP(J_0)(X,\xi,\xi,X')$. By Lemma~\ref{lem:modelsys}(c), with $c=\Hb O\vb\in\R^n$, $|c|=\Hb>0$,
\[
\xb^i=c_i\,\ub^{-p_i},\qquad\xb^0=\Bigl(\sum_ic_i^2\,\ub^{-2p_i}\Bigr)^{1/2},
\]
the second because $\xb$ is null with $\xb^0>0$. For $u>0$ let $w(u)\in\R^n$ be the unit vector with the components
\[
w_i(u)=c_i\,u^{-p_i}\Bigl(\sum_jc_j^2\,u^{-2p_j}\Bigr)^{-1/2}.
\]
It is a real-analytic function of $u\in(0,\infty)$, and $\xb(z)=\xb^0(z)\,(1,w(\ub(z)))$. By Proposition~\ref{prop:tidal} and Lemma~\ref{lem:alg}(b), the matrix
\[
\Theta(u)=\bigl(I-w(u)w(u)^{\tp}\bigr)\,B_{J_0}(w(u))\,\bigl(I-w(u)w(u)^{\tp}\bigr)
\]
vanishes for $u=\ub(z)$, $0\le z\le1$, that is, for $u$ in the interval $[1,1+\lambda]$ (Lemma~\ref{lem:limitchart}(a)). Its entries are real-analytic on $(0,\infty)$. Hence $\Theta(u)=0$ for all $u>0$: \emph{the tidal condition holds along the whole null geodesic of the model, down to its singularity.}

Let $p_*=\max\{p_i:\ c_i\neq0\}$. As $u\to0$ we have $u^{-p_i}/u^{-p_*}=u^{p_*-p_i}\to0$ whenever $p_i<p_*$. So $w(u)$ converges to the unit vector $w^0$ with $w^0_i=c_i\bigl(\sum_{p_j=p_*}c_j^2\bigr)^{-1/2}$ if $p_i=p_*$ and $w^0_i=0$ otherwise. It satisfies $J_0w^0=p_*w^0$, and by continuity $y^{\tp}B_{J_0}(w^0)y=0$ for all $y\perp w^0$. Suppose that $p_*\ge0$. Then $p_1<p_*$, so $w^0_1=0$ and $\epsilon_1\perp w^0$, and
\[
0=\epsilon_1^{\tp}B_{J_0}(w^0)\epsilon_1=p_1-p_1^2+p_*\,p_1=p_1\,(1+p_*-p_1),
\]
which is impossible because $p_1<0$ and $1+p_*-p_1>0$. Therefore $p_*<0$: \emph{the geodesic moves only along directions with negative exponents.} By \eqref{eq:modelgeo},
\[
\ub''=(\xb^0)'=-\ub^{-1}\sum_ip_i\,c_i^2\,\ub^{-2p_i}>0 .\qedhere
\]
\end{proof}

For the Schwarzschild exponents $(-\frac13,\frac23,\frac23)$ and $c=(1,0,0)$ the matrix $\Theta$ does vanish identically; the tidal condition cannot exclude this ray.

Let $h=\sqrt{1+\lambda}$, and for small $s>0$ let
\[
d(s)=\frac{a(hs)-a(s)}{s},
\]
where $a$ is the function \eqref{eq:adef}: $d(s)\,s$ is the length, in the chart $\varphi$ of the extension, of the piece of the witness between the times $s$ and $hs$.

\begin{lemma}[Two consecutive intervals]\label{lem:two}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $0<d(s)\le2(h-1)$ for all sufficiently small $s>0$.
\item Let $(A_{s_k},Q_{s_k})$ be a convergent witness sequence with limiting geodesic $(\xb,\Pb,\ub)$, and let $\bar z\in(0,1)$ be the number with $\ub(\bar z)=h$. Then
\[
\frac{d(hs_k)}{d(s_k)}\ \longrightarrow\ \frac{1-\bar z}{h\,\bar z}\ <\ 1 .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $a$ is strictly increasing, so $d>0$. For small $s$ the piece of the witness between the times $s$ and $hs$ is a timelike path in $M$ on which $t\le t_0$; its length is at most $\int\alpha\,\dd t\le\frac32(h-1)s$. In the chart it is the segment $b\mapsto(b,0)$, $a(s)\le b\le a(hs)$, and $-\kt(E_0,E_0)\ge7/8$ there; so its length is at least $\sqrt{7/8}\,(a(hs)-a(s))$.

(b) The function $\ub$ is continuous and strictly increasing with $\ub(0)=1$ and $\ub(1)=1+\lambda=h^2$ (Lemma~\ref{lem:limitchart}(a)), so $\bar z$ exists and is unique. By Lemma~\ref{lem:convex}, $\ub$ is strictly convex, so $\ub(z)<1+(h^2-1)z$ for $0<z<1$. At $z=1/(1+h)$ the right-hand side is $h$; hence $\ub(1/(1+h))<h=\ub(\bar z)$, so $\bar z>1/(1+h)$, which is the inequality $(1-\bar z)/(h\bar z)<1$.

Write $A_k,Q_k,F_k,D_k,\Delta_k,\mathsf Z_k$ for the objects with index $s_k$, as in the proof of Proposition~\ref{prop:rigid}. The function $z\mapsto t(F_k(zE_0))$ is continuous and strictly increasing, since $z\mapsto F_k(zE_0)$ is a timelike path, with the values $s_k$ at $z=0$ and $h^2s_k$ at $z=1$. Let $z_k\in(0,1)$ be the parameter with
\[
t(R_k)=h\,s_k,\qquad R_k=F_k(z_kE_0).
\]
By Lemma~\ref{lem:limitchart}(a), $\ub(z_k)\to h$, hence $z_k\to\bar z$. The point $z_kE_0$ lies in $\Omega$, so $R_k\in I(A_k,Q_k)$ and, by Lemma~\ref{lem:inside}(b) and (d),
\[
T(A_k,R_k)=s_kD_k\,z_k,\qquad T(R_k,Q_k)=s_kD_k\,(1-z_k),
\]
while $s_kD_k/\Delta_k\to1$. Let $U$ be the limit of $\mathsf Z_k(R_k)$ along a subsequence. By Corollary~\ref{cor:sep}, $d_0(U)=\bar z$ and $d_0(E_0-U)=1-\bar z$. So $U$ and $E_0-U$ are future-directed timelike vectors whose Minkowski lengths add up to the length of their sum $E_0$; they are parallel, and $U=\bar zE_0$. Hence $\mathsf Z_k(R_k)\to\bar zE_0$ for the whole sequence.

Now let $B_k=\beta(a(hs_k))$ be the point of the witness at the same time $hs_k$. It lies in $I(A_k,Q_k)$, and $\mathsf Z_k(B_k)=\mu_kE_0$ with
\[
\mu_k=\frac{a(hs_k)-a(s_k)}{a(h^2s_k)-a(s_k)}\in(0,1).
\]
We claim that $\mu_k\to\bar z$. If not, $\mu_k\to\mu\neq\bar z$ along a subsequence. If $\mu>\bar z$, then $d_0(\mu E_0-\bar zE_0)>0$ and Corollary~\ref{cor:sep} gives $R_k\ll B_k$ for large $k$; if $\mu<\bar z$, it gives $B_k\ll R_k$. Both are impossible, because $t(R_k)=t(B_k)$ and $t$ increases strictly along timelike paths. So $\mu_k\to\bar z$, and
\[
\frac{d(hs_k)}{d(s_k)}=\frac{a(h^2s_k)-a(hs_k)}{h\,\bigl(a(hs_k)-a(s_k)\bigr)}=\frac{1-\mu_k}{h\,\mu_k}\ \longrightarrow\ \frac{1-\bar z}{h\,\bar z}.\qedhere
\]
\end{proof}

In words: the extension forces the middle point of the witness to divide the chart segment in the ratio in which the time $h$ divides the affine parameter of the limiting light ray; and because that ray runs along directions that expand towards the singularity, its time function is convex, which makes the later of two consecutive intervals shorter in the chart, relative to its duration, than the earlier one.

\section{Proofs of the main results}\label{sec:proofs}

\begin{proof}[Proof of Theorem~\ref{thm:local}]
Suppose that a $C^0$-extension has a past witness $\tilde\gamma$ with label $x_0$, where $p_1(x_0)<0$ or $\nf(\kappa(x_0))>0$. We use the notation of Sections~\ref{sec:tools} to~\ref{sec:neg} with $\lambda=\lambda_1$. Choose $s_k\to0$ such that the witness sequence $(A_{s_k},Q_{s_k})$ is convergent. Its matrix $J_0=\kappa(x_0)$ is not zero in either case, since $\nf(0)=0$. By Proposition~\ref{prop:tidal} at $z=0$ and Lemma~\ref{lem:alg}(b), (c), the limit is null: $\xb(0)=\Hb(1,\vb)$ with $|\vb|=1$, and $y^{\tp}B_{J_0}(\vb)y'=0$ for all $y,y'\perp\vb$.

\emph{The case $\nf(\kappa(x_0))>0$.} By Lemma~\ref{lem:alg}(d) the trace of $B_{J_0}(\vb)$ on $\vb^\perp$ is at least $\nf(J_0)>0$. This contradicts the last statement.

\emph{The case $p_1(x_0)<0$.} We claim that there are $\theta<1$ and $s_0>0$ with
\begin{equation}\label{eq:theta}
d(hs)\le\theta\,d(s)\qquad\text{for }0<s\le s_0 .
\end{equation}
Otherwise there is a sequence $s_k\to0$ along which $d(hs_k)/d(s_k)$ converges to a limit in $[1,\infty]$. After passing to a subsequence the witness sequence $(A_{s_k},Q_{s_k})$ is convergent, and Lemma~\ref{lem:two}(b) gives a limit smaller than $1$. This proves \eqref{eq:theta}. Now fix $r\in(0,s_0]$ so small that Lemma~\ref{lem:two}(a) holds for all $s\le r$. Applying \eqref{eq:theta} to $s=r/h,\ r/h^2,\dots$ we get, for every $j\ge1$,
\[
d(r)\le\theta\,d(r/h)\le\dots\le\theta^j\,d(r/h^j)\le2(h-1)\,\theta^j .
\]
Letting $j\to\infty$ gives $d(r)\le0$, which contradicts Lemma~\ref{lem:two}(a).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:global}]
Let $x_0$ be the label of a past witness. By Theorem~\ref{thm:local}, $p_1(x_0)\ge0$ and $\nf(\kappa(x_0))\le0$. For $n=1$ this says that the exponent is in $[0,1)$. For $n\ge2$ all exponents at $x_0$ lie in $[0,1)$, and by \cite[Lemma~9.1(c)]{P3} the inequality $\nf\le0$ then means that at most one of them is positive. (Directly: for exponents in $[0,1)$ every term of $\sum_{j\ne i}p_j(1+p_i-p_j)$ is non-negative and a term is positive exactly when $p_j>0$; so $\nf>0$ if and only if for every $i$ some $p_j$ with $j\neq i$ is positive, that is, if and only if at least two exponents are positive.) So $x_0$ is exceptional.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:einstein}]
At an exceptional point the exponents are $(0,\dots,0,p)$ with $0\le p<1$, and their sum is $p<1$. So there is no exceptional point, and Theorem~\ref{thm:global} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
By the remark after Definition~\ref{def:class}, the spacetime is that of a Kasner-like big bang with $\vp=0$ and constant exponents $p_1,\dots,p_n$. If one of them is negative or at least two are positive, there is no exceptional point, and the spacetime is past $C^0$-inextendible by Theorem~\ref{thm:global}.

Conversely let no exponent be negative and at most one positive; after renumbering the coordinates, $p_1=p\in[0,1)$ and $p_2=\dots=p_n=0$. If $p=0$, the metric is $-\dd t^2+\sum_i(\dd x^i)^2$, and the inclusion of $(0,t_1)\times\T^n$ into $(-1,t_1)\times\T^n$ with the metric given by the same formula is a $C^0$-extension; the curve $\sigma\mapsto(\sigma t_1',x)$, $0\le\sigma\le1$, with any $t_1'\in(0,t_1)$, is a past witness. If $0<p<1$, we use the map of \cite[Proposition~10.4]{P3}. Let
\[
\Sigma=\frac{t^{1+p}}{1+p},\qquad X=x^1-\frac{t^{1-p}-1}{1-p}\ \ (\mathrm{mod}\ 2\pi),\qquad\Sigma_1=\frac{t_1^{1+p}}{1+p}\in(0,\infty].
\]
The map $(t,x^1,x^2,\dots,x^n)\mapsto(\Sigma,X,x^2,\dots,x^n)$ is a diffeomorphism of $(0,t_1)\times\T^n$ onto the subset $\{\Sigma>0\}$ of $\Mt=(-\infty,\Sigma_1)\times\T^n$, and it carries the metric to
\[
2\,\dd\Sigma\,\dd X+c(\Sigma)\,\dd X^2+\sum_{i\ge2}(\dd x^i)^2,\qquad c(\Sigma)=t^{2p}=\bigl((1+p)\Sigma\bigr)^{2p/(1+p)} .
\]
With $c(\Sigma)=0$ for $\Sigma\le0$ this is a continuous Lorentzian metric on $\Mt$. As in \cite[Proposition~10.4]{P3}, for small $\varepsilon>0$ the curve $\tau\mapsto(\Sigma,X,x^2,\dots)=(\varepsilon\tau,-\varepsilon\tau,0,\dots,0)$, $0\le\tau\le1$, is a past witness at a point of $\{\Sigma=0\}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cover}]
Let $\Pi=\mathrm{id}\times\pi$ and $g'=\Pi^*g$, and lift the cover, the frames and the maps $\kappa$ to the sets $\pi^{-1}(U_a)$, $1\le a\le r$. Then (ii) to (v) of Definition~\ref{def:class} hold on $M'$ with the same $\vp$, the exponents at $x'\in N'$ are those at $\pi(x')$, the metric $h'_{\rm ref}=\pi^*h_{\rm ref}$ is complete, and $\pi$ does not increase distances. The proof of \cite[Corollary~1.7]{P3} goes through the places where the compactness of $N$ is used in Sections~3 to~7 of \cite{P3} and shows that all statements quoted in Section~\ref{sec:tools} hold for $M'$, with the same constants, with $d'_{\rm ref}$ in place of $d_{\rm ref}$, and with the patch $\pi^{-1}(U_a)$, $a=a(\pi(x'))$, and the closed set $\pi^{-1}(K_a)$ for a base point over $x'$. In the present paper compactness is used at two further places. In the proof of Lemma~\ref{lem:label}, the Cauchy family $x(\sigma)$ converges because $d'_{\rm ref}$ is complete. And in Section~\ref{sec:conv-seq}, a convergent subsequence is extracted; we need this only for witness sequences, whose base points converge to the label by Lemma~\ref{lem:label}, and the number of patches is still finite. With these remarks Sections~\ref{sec:sep} to~\ref{sec:neg} and the proof of Theorem~\ref{thm:local} apply to $M'$ word for word, with $J_0=\kappa(\pi(x_0'))$.
\end{proof}

The next statement transfers the result from the collar $(0,t_1)\times N$ to a larger spacetime. It is \cite[Proposition~10.5]{P3} with a weaker hypothesis.

\begin{proposition}\label{prop:collar}
Let $(D,g_D)$ be a second countable, time-oriented Lorentzian manifold with a continuous metric, and let $(M,g)$ be the spacetime of a Kasner-like big bang without exceptional points, $M=(0,t_1)\times N$. Suppose that $M$ is an open subset of $D$, that $g_D=g$ on $M$ with the same time orientation, and that for some $t_S\in(0,t_1)$ every inextendible timelike path of $D$ meets the slice $\{t_S\}\times N$; this holds if that slice is a Cauchy hypersurface of $D$. Then $(D,g_D)$ is past $C^0$-inextendible.
\end{proposition}

\begin{proof}
The proof of \cite[Proposition~10.5]{P3} shows that a $C^0$-extension of $D$ with a non-empty past boundary gives a $C^0$-extension of $(M,g)$ with a non-empty past boundary: either the restriction of the given embedding to $M$, or the inclusion of $M$ in $D$. It uses the focusing condition only to exclude these by \cite[Theorem~1.5]{P3}. Here they are excluded by Theorem~\ref{thm:global}.
\end{proof}

\section{Examples, and the limits of the theorem}\label{sec:limits}

\begin{example}[The Schwarzschild singularity]\label{ex:schw}
Let $m>0$ and $0<r_0<2m$. On the region $0<r<r_0$ of the Schwarzschild interior the metric is
\[
g=-\Bigl(\frac{2m}r-1\Bigr)^{-1}\dd r^2+\Bigl(\frac{2m}r-1\Bigr)\dd\tau^2+r^2g_{S^2},
\]
where $\tau$ is the Killing coordinate, which is spacelike here. We take $\tau$ in a circle $\R/\ell\mathbb Z$ and the time orientation in which $r$ increases, so that the singularity lies in the past; the other time orientation is treated by reversing time. Let
\[
t(r)=\int_0^r\sqrt{\frac{\rho}{2m-\rho}}\,\dd\rho=r^{3/2}\,G(r),\qquad G(r)=\int_0^1\sqrt{\frac{\sigma}{2m-r\sigma}}\,\dd\sigma ,
\]
the proper time from the singularity along the curves of constant $\tau$ and constant angles; $G$ is analytic near $r=0$ with $G(0)=\frac23(2m)^{-1/2}$. Then $N=S^1\times S^2$, $t_1=t(r_0)$ and
\[
g=-\dd t^2+a_1(t)^2\dd\tau^2+a_2(t)^2g_{S^2},\qquad a_1=\Bigl(\frac{2m}r-1\Bigr)^{1/2},\quad a_2=r .
\]
Cover $S^2$ by two open discs $V_1,V_2$ such that a smooth orthonormal frame $(E_2,E_3)$ of the round metric exists on a neighbourhood of the closure of each, and on $(0,t_1)\times S^1\times V_a$ take $e_1=a_1^{-1}\partial_\tau$, $e_2=a_2^{-1}E_2$, $e_3=a_2^{-1}E_3$. The lapse is $1$. For a metric of this form, with scale factors that depend on $t$ only and a frame that is the rescaling of a frame independent of $t$, one has $\nabla_{e_I}\partial_t=(\dot a_I/a_I)e_I$ and $[\partial_t,e_I]=-(\dot a_I/a_I)e_I$, hence $\nabla_{\partial_t}e_I=0$: the frame is parallel along $\partial_t$, and $k_{IJ}=(\dot a_I/a_I)\delta_{IJ}$. With $\dd r/\dd t=\sqrt{(2m-r)/r}$,
\[
t\,k_{11}=-\frac{m\,G(r)}{\sqrt{2m-r}}=-\frac13+O(r),\qquad t\,k_{22}=t\,k_{33}=G(r)\sqrt{2m-r}=\frac23+O(r).
\]
These are analytic functions of $r$ alone; so $e_L(t\,k_{IJ})=0$, and since $t\,\partial_t=G(r)\sqrt{2m-r}\;r\,\partial_r$, also $t\,\partial_t(t\,k_{IJ})=O(r)$. The coefficients $\gamma_{IJK}$ are $r^{-1}$ times the connection coefficients of the frame $(E_2,E_3)$ on the unit sphere if all indices are in $\{2,3\}$, and zero otherwise; so $t\,|\gamma|\le Ct/r=O(r^{1/2})$ and $t^2|e_L\gamma|\le Ct^2/r^2=O(r)$. Since $r$ is comparable to $t^{2/3}$, Definition~\ref{def:class} holds with $\vp(t)=Ct^{1/3}$ and $\kappa=\diag(-\frac13,\frac23,\frac23)$. The exponents are $(-\frac13,\frac23,\frac23)$ at every point. They satisfy $\sum_ip_i=\sum_ip_i^2=1$, so $\nf=0$, and Theorem~\ref{thm:local} applies through the negative exponent: the spacetime is past $C^0$-inextendible, and by Corollary~\ref{cor:cover} so is the region $0<r<r_0$ with $\tau\in\R$. This is the singularity for which the light rays in the $\tau$ direction pass the tidal test (Section~\ref{sec:neg}).
\end{example}

\begin{example}[A mixed singularity]\label{ex:mixed}
For the exponents $p=\bigl(\frac{1-2q}3,\frac{1+q}3,\frac{1+q}3\bigr)$ with $q=\cos\bigl(\frac{1-\cos x^1}4\bigr)$ of Section~\ref{sec:examples} we have $\frac12<\cos\frac12\le q\le1$, so $p_1<0<p_2=p_3<1$ everywhere, $\sum_ip_i=1$ and $\sum_ip_i^2=\frac13\bigl(1+2q^2\bigr)\le1$ with equality exactly where $x^1\in2\pi\mathbb Z$. So $\nf=1-\sum_ip_i^2$ vanishes on a hypersurface and is positive elsewhere: Theorem~\ref{thm:global} applies beyond the focusing hypothesis of \cite{P3}. For the overlap with \cite{Mi,G,G2,KL}, in particular the local variable-exponent result of \cite{KL}, see Section~\ref{sec:earlier}.
\end{example}

\begin{example}[A negative exponent with shrinking diameter]\label{ex:box}
On $(0,\infty)\times\T^5$, with coordinates $(x,y,z,r,w)$ on $\T^5=\R^5/(2\pi\mathbb Z)^5$, let
\[
g=-\dd t^2+t^{2q_1}\dd x^2+t^{2q_1}\dd y^2+t^{2q_3}\bigl(\dd z-\sin x\,\dd y\bigr)^2+t^{2q_4}\dd r^2+t^{2q_5}\dd w^2,
\]
\[
q_1=\tfrac1{10},\qquad q_3=-\tfrac13,\qquad q_{4,5}=\tfrac{17\mp\sqrt{102}}{30}\ \ (\approx0.230,\ 0.903).
\]
The coframe $\dd x,\dd y,\dd z-\sin x\,\dd y,\dd r,\dd w$ is dual to the frame $X_1=\partial_x$, $X_2=\partial_y+\sin x\,\partial_z$, $X_3=\partial_z$, $X_4=\partial_r$, $X_5=\partial_w$, whose only non-zero bracket is $[X_1,X_2]=\cos x\,X_3$. With $e_I=t^{-q_I}X_I$ $(q_2=q_1)$ the computation of Example~\ref{ex:schw} gives lapse $1$, a frame that is parallel along $\partial_t$, and $t\,k=\diag(q_1,q_1,q_3,q_4,q_5)$ exactly. The only non-zero brackets of the frame are $[e_1,e_2]=-[e_2,e_1]=t^{q_3-2q_1}\cos x\,e_3$, so $t\,|\gamma|\le Ct^{1+q_3-2q_1}=Ct^{7/15}$ and $t^2|e_L\gamma|\le Ct^{2+q_3-3q_1}=Ct^{41/30}$. Hence this is a Kasner-like big bang with constant exponents $(-\frac13,\frac1{10},\frac1{10},q_4,q_5)$, which satisfy $\sum_ip_i=\sum_ip_i^2=1$, and it is past $C^0$-inextendible by Theorem~\ref{thm:local}. (It is not claimed to solve the vacuum equations.)

The $z$ direction expands like $t^{-1/3}$ towards the singularity. Nevertheless, for $0<\delta\le1$ the intrinsic diameter of the box $Q_\delta=[-\delta,\delta]^5$ in the slice $\{t\}\times\T^5$, measured by curves inside the box, tends to zero as $t\to0$. Indeed, along $X_1$ and along $X_2$ lengths are $t^{1/10}$ times coordinate lengths. Moving along $X_1$ to $x=0$, then along $X_2=\partial_y$ there, along $\partial_r$ and $\partial_w$, and back along $X_1$, one can change $x,y,r,w$ to any values in the box without changing $z$, at a cost of at most $6\delta\,t^{1/10}+2\delta(t^{q_4}+t^{q_5})$. And the loop that goes from $x=0$ along $X_1$ to $x=\pm\delta$, along $\pm X_2$ for a parameter length $b\le\delta$, back along $X_1$ to $x=0$ and back along $\mp X_2=\mp\partial_y$ returns to the same $x,y,r,w$ and changes $z$ monotonically by $\pm b\sin\delta$, with the four signs at our disposal; it has length at most $4\delta\,t^{1/10}$ and stays in the box if its end point does and the sign of the $y$-excursion is chosen towards the inside. At most $2/\sin\delta+1$ such loops change $z$ by any amount up to $2\delta$. Thus the intrinsic diameter of coordinate boxes need not blow up in the class of Definition~\ref{def:class}, even with a negative exponent. An argument requiring such growth would at least need a different choice of regions. This example was found by the AI run described in Section~\ref{sec:method}.
\end{example}

\subsection*{Sharpness and the role of the hypotheses}

\emph{The sign condition.} By Theorem~\ref{thm:exact} the hypothesis of Theorem~\ref{thm:local} cannot be weakened for constant exponents: every exact torus model whose points are exceptional has an extension. Theorem~\ref{thm:global} leaves open what happens when some points are exceptional and others are not; it only says that every past witness then comes out of an exceptional point. We also do not know whether every Kasner-like big bang all of whose points are exceptional is extendible.

\emph{The bound on the exponents.} The metric $-\dd t^2+t^2\dd x^2+\sum_{i\ge2}(\dd x^i)^2$ on $(0,\infty)\times\T^n$ has the exponents $(0,\dots,0,1)$, which satisfy the vacuum relations $\sum_ip_i=\sum_ip_i^2=1$. It is flat, and it is extendible: with $T=t^2$ and $\psi=x-\log t$ it becomes $\dd T\,\dd\psi+T\,\dd\psi^2+\sum_{i\ge2}(\dd x^i)^2$, which is an analytic Lorentzian metric for all $T\in\R$ (Misner's space times a flat torus), and the curve $\tau\mapsto(T,\psi)=(\tau/2,-\tau/2)$ is a past witness. So Corollary~\ref{cor:einstein} fails if (v) is weakened to $p_i\le1$, even under the vacuum relations. The example fails the sign hypothesis of Theorem~\ref{thm:local}. Whether that theorem survives under its sign condition when some $p_i\ge1$ remains open here. We use (v) in \eqref{eq:expand}, in the shrinking of $\cZ(A)$ and in \cite[Proposition~5.4]{P3}.

\emph{Compactness.} If a point $x_0$ is removed from $N$, the inclusion of $(0,t_1)\times(N\setminus\{x_0\})$ into $(0,t_1)\times N$ is a $C^0$-extension with a non-empty past boundary, while (ii) to (v) still hold \cite[Section~10]{P3}. So compactness cannot be dropped without a replacement such as the covering property of Corollary~\ref{cor:cover}.

\subsection*{What is not covered}

The local and global theorems say nothing about singularities at which $t\,k$ has no limit, such as the oscillatory singularities expected for generic vacuum solutions in $3+1$ dimensions; about exponents equal to or greater than $1$; about the future of these spacetimes; or about boundary points of an extension that are not past end points of timelike curves. They are statements about classes of mathematical spacetimes. Whether the singularity in the past of the observed universe belongs to such a class is a separate question, which this paper does not address.

\section{Solutions of the Einstein equations}\label{sec:einstein}

\begin{proof}[Proof of Theorem~\ref{thm:einstein}]
(a) For the solutions of \cite[Theorem~6.1]{FRS}, \cite[Proposition~11.3(a)]{P3} shows, from the estimates (6.3) to (6.7) stated in that theorem and the structure equations of \cite[Section~2]{FRS}, that (i) to (iv) of Definition~\ref{def:class} hold on $(0,1)\times\T^n$ with $\vp(t)=Ct^\sigma$, that the eigenvalues of $\kappa(x)$ are the final exponents $q^{(\infty)}_I(x)$, and that $\sum_Iq^{(\infty)}_I=1$ at every point \cite[(6.7)]{FRS}; no condition on the scalar field is used for this. By \cite[(6.6)]{FRS} the final exponents differ from the background exponents $\tilde q_I$ by at most a constant times the norm of the perturbation of the data, and by \cite[(3.6)]{FRS}, $\tilde q_I<q<1-2\sigma$ with the parameters $q$ and $\sigma$ fixed there. So for sufficiently small data all final exponents are less than $1$, which is (v).

The solutions of \cite[Theorem~6.6]{FRS} are vacuum solutions on $(0,1]\times\T^3$ with a hypersurface-orthogonal Killing field, near a Kasner solution whose exponents satisfy $\sum_I\tilde q_I=\sum_I\tilde q_I^2=1$ and $\max_I\tilde q_I<1$. That theorem states that the conclusions of \cite[Theorem~6.1]{FRS} hold for them, with the scalar field equal to zero, under the parameter condition \cite[(6.10)]{FRS}, which contains $|\tilde q_I|<q<1-2\sigma$. In particular \cite[Theorem~6.6]{FRS} uses the Fermi--Walker equation (2.8) and gives the same conclusions for the reduced system of its Proposition~2.2. Thus the structure equations (2.8)--(2.10), (2.15)--(2.26) and the norms (3.2)--(3.5) of \cite{FRS} still apply with the scalar field zero and the frame adapted to the symmetry. The proof of \cite[Proposition~11.3(a)]{P3} uses the background exponents only through these inequalities, as noted there. Thus the same verification of (i) to (iv) and the small-data estimate apply.

For either family, write $q_I=q_I^{(\infty)}(x)$ at a fixed point. The two relations recalled after Corollary~\ref{cor:einstein}, here \cite[(6.7)]{FRS}, give
\[
\sum_I q_I=1,\qquad \sum_I q_I^2=1-B^{(\infty)}(x)^2\le1 .
\]
Consequently each $q_I\le1$. If any $q_I=1$, the sum of the remaining squares is zero, so all other entries vanish. Conversely a permutation of $(1,0,\dots,0)$ violates (v). This proves the equivalence used in (a), with no further smallness assumption.

(b) By \cite[Proposition~11.3(c)]{P3}, (i) to (v) hold, with $\vp(t)=Ct^{\sigma/4}$, and the limiting exponents $\mathring p_I$ satisfy $\sum_I\mathring p_I=1$ at every point; no condition on the limit of the scalar field is used for this.

In both cases Corollary~\ref{cor:einstein} gives past $C^0$-inextendibility, and Proposition~\ref{prop:collar} gives the conclusion for a fixed slice. Even if the slice met depends on the path, the conclusion follows directly. Given a past witness for the larger spacetime, continue its interior part to the future as an inextendible timelike path there. For example, after an initial segment follow a smooth future timelike field on its maximal interval. Such a field exists by a partition of unity and convexity of the future cones, and a maximal orbit has no future endpoint in the manifold, by a flow box. The path has no past endpoint there since its limit in the extension lies outside. By hypothesis it enters $M$. Take the component of the open set of parameters in $M$ containing an interior visit. At its left endpoint the curve is on the boundary of $M$ in the extension, by continuity and openness. A short segment to the right, using the outgoing branch at a join, is a past witness for $M$, a contradiction. This argument also works for a $C^1$ witness.

As in \cite{P3}, for the slab $(0,1]\times\T^n$ of (a), \cite[Lemma~10.6]{P3} shows that a spacetime in which the last slice $\{1\}\times\T^n$ is a Cauchy hypersurface has the property required in Proposition~\ref{prop:collar}.
\end{proof}

\begin{remark}\label{rem:vacuum31}
Two families of vacuum solutions in $3+1$ dimensions are covered. The first consists of the developments under the hypotheses of Theorem~\ref{thm:einstein}(a) and \cite[Theorem~6.6]{FRS}, for polarised $U(1)$-symmetric vacuum data on $\T^3$ sufficiently close to the data of a Kasner solution with exponents less than $1$; this is an open set of data within the symmetry class, and the limiting exponents may vary from point to point. For comparison, Dong \cite[Theorem~5.2]{Dong} gives a Fuchsian proof of past stability and curvature blow-up for polarised $U(1)$ vacuum perturbations of Kasner data on $\T^3$ under the hypotheses there. Urban \cite[Corollary~1.2]{Urban} obtains curvature blow-up and past $C^2$-inextendibility for related polarised vacuum perturbations built over closed orientable surfaces. Our membership argument uses the estimates of \cite{FRS}. The second family is Example~\ref{ex:schw}. We have read the statement of \cite[Theorem~6.6]{FRS}; as everywhere in this section, the proofs of the sources were not checked.
\end{remark}

\begin{remark}\label{rem:further}
The AI run described in Section~\ref{sec:method} also audited, and its AI referees accepted, the membership in the class of Definition~\ref{def:class} of further families: the vacuum solutions without symmetry constructed from data on the singularity by Fournodavlos and Luk \cite{FL}, for which a continuous inextendibility statement is already claimed in \cite{KL}; the developments of Franco-Grisales \cite{F} without the condition $p_1>0$ that was imposed in \cite[Theorem~1.9(d)]{P3}; and collars obtained from \cite[Theorem~24]{FR} after a change of the time function. These verifications have not been written into the present text, and they are not part of its claims.
\end{remark}

\section{Spacetimes with no continuous extension at all}\label{sec:two}

We now use smooth embeddings and witnesses. We use \cite[Lemma~1.8]{S23} in the following form. For a time-oriented Lorentzian manifold, a smooth isometric embedding into a continuous Lorentzian manifold of the same dimension with nonempty image boundary has either a past witness as in Definition~\ref{def:past} or a future witness. The latter is a smooth timelike curve on $[0,1]$, timelike also at the endpoints, in the image and future directed there on $[0,1)$, with endpoint on the image boundary. No time orientation of the target is needed.

In \cite[Section~2 and Definition~3.1]{GLS} a spacetime has a smooth connected paracompact manifold and a time-orientable Lorentzian metric. A $C^0$-extension embeds the original spacetime smoothly and isometrically as a proper subset of such a spacetime of the same dimension with continuous metric. With time orientations chosen, its future boundary consists of the endpoints on the boundary of smooth future directed timelike curves on $[0,1]$ lying in the image on $[0,1)$. By \cite[Theorem~3.6]{GLS} this boundary is empty if the original metric is at least $C^2$, the spacetime is globally hyperbolic and it is future timelike geodesically complete.

\begin{proposition}\label{prop:two}
Let $(D,g_D)$ be a connected, second countable, time-oriented Lorentzian manifold with a metric of class $C^2$ that is globally hyperbolic and future timelike geodesically complete, and suppose that it contains the spacetime of a Kasner-like big bang without exceptional points as in Proposition~\ref{prop:collar}. Then $(D,g_D)$ has no $C^0$-extension.
\end{proposition}

\begin{proof}
Suppose $\iota:D\to\tilde D$ is a $C^0$-extension. Restrict the target to $Y$, the union of $\iota(D)$ and a connected coordinate neighbourhood of a boundary point. These open sets meet and each is connected and second countable. Thus $Y$ is connected and second countable, and the chosen point remains on the boundary. By \cite[Lemma~1.8]{S23} and Proposition~\ref{prop:collar} there must be a future witness $\sigma$ in $Y$.

Form the double cover of $Y$ whose points are pairs $(y,C)$ with $C$ a component of the timelike cone at $y$. A local timelike field labels its two sheets, so the projection is a smooth local diffeomorphism. Pull back the metric and choose the cone projecting to $C$ as future at $(y,C)$. Lift $\iota$ by choosing at $\iota(x)$ the cone containing the images of future timelike vectors at $x$. This continuous choice gives a smooth time-orientation preserving isometric embedding $\hat\iota$. Lift $\sigma$ by the cone containing $\sigma'$ all the way to parameter $1$. This is a smooth future directed timelike curve, lying in $\hat\iota(D)$ up to its endpoint. The endpoint is outside that image by projection and in its closure by continuity.

Take the component containing $\hat\iota(D)$, which contains the whole lifted curve. The finite cover is Hausdorff and second countable (lift a countable basis of evenly covered sets). Thus the component and $D$ are paracompact. This is a proper extension in the sense of \cite{GLS} with a future boundary point, contradicting their Theorem~3.6.
\end{proof}

\begin{corollary}\label{cor:exactfull}
Let $n\ge1$ and let $p_1,\dots,p_n\in[-1,1)$ be constants such that one of them is negative or at least two are positive. Then the spacetime
\[
\Bigl((0,\infty)\times\T^n,\ \ -\dd t^2+\sum_{i=1}^nt^{2p_i}\,(\dd x^i)^2\Bigr)
\]
has no $C^0$-extension. In particular this holds for $\sum_ip_i=\sum_ip_i^2=1$ with all $p_i<1$: no vacuum Kasner spacetime on a torus can be continued, in either direction of time, except the flat ones with exponents $(1,0,\dots,0)$.
\end{corollary}

\begin{proof}
The spacetime is that of a Kasner-like big bang without exceptional points (see the calculation after Definition~\ref{def:class}), and Proposition~\ref{prop:collar} applies with $D=M$ once we know that every inextendible timelike path meets every slice. Since the lapse is $1$ and $\T^n$ is compact, this follows as in Step~2 of the proof of \cite[Lemma~10.6]{P3}: on a path along which $t$ stays in a compact subinterval of $(0,\infty)$, the coordinates $x$ have finite length and the path has end points. The same argument applies to causal curves, so the slices are Cauchy hypersurfaces and the spacetime is globally hyperbolic. It remains to show future timelike geodesic completeness. Along a future-directed timelike geodesic with proper time $\tau$ the quantities $c_i=t^{2p_i}\,\dd x^i/\dd\tau$ are constant, and
\[
\frac{\dd t}{\dd\tau}=\Bigl(1+\sum_ic_i^2\,t^{-2p_i}\Bigr)^{1/2}>0 .
\]
If $t$ stays bounded along the geodesic, then it stays in a compact set together with its velocity, so it is defined for all $\tau\ge0$. Otherwise $t\to\infty$, and the proper time needed is $\int^\infty(1+\sum_ic_i^2t^{-2p_i})^{-1/2}\dd t$. Since $-2p_i\le2$, the integrand is at least $C^{-1}t^{-1}$ for large $t$, and the integral diverges. For the last statement, $\sum_ip_i^2=1$ gives $|p_i|\le1$, and $\sum_ip_i=1$ excludes an exceptional point.
\end{proof}

For every dimension in Corollary~\ref{cor:exactfull}, the past obstruction when some exponent is negative also follows from \cite[Corollary~4.4]{G} as shown in Section~\ref{sec:earlier}. Combining it with the completeness argument above and the reduction to \cite{GLS} gives the two-sided conclusion in that case. The result of \cite{Mi} itself is for the vacuum models on $\R^n$, $n\ge3$. An exponent below $-1$ makes some timelike geodesics future incomplete, and we make no statement then.

\begin{remark}\label{rem:fu}
Proposition~\ref{prop:two} needs a complete future, which the existence theorems near a Big Bang do not provide: they construct the solution between the singularity and the initial hypersurface. A family for which both ends are controlled is that of Fajman and Urban \cite{FU}: small perturbations, without symmetry, of the scalar field FLRW solutions in $3+1$ dimensions whose slices are compact quotients of hyperbolic space, which have a Big Bang in the past and expand for ever. Under a spectral condition on the spatial manifold, the source proves that these solutions are future complete and that their curvature blows up at the Big Bang, which gives inextendibility with a $C^2$ metric. The AI run described in Section~\ref{sec:method} derived from the estimates stated in \cite{FU} that the past end of these solutions is a Kasner-like big bang with all exponents close to $\frac13$, to which already \cite[Theorem~1.5]{P3} applies, and concluded with the argument of Proposition~\ref{prop:two} that their maximal globally hyperbolic developments have no $C^0$-extension at all. That derivation was accepted by two rounds of the run's AI referees. It has not been re-derived for the present text, and it is not among the claims of this paper; we record it because it would be a statement of strong cosmic censorship in its continuous form for an open set of initial data.
\end{remark}

\paragraph{Status of the verification.} AI systems found and refereed a first proof. A further independent AI referee read the rewritten proof and its findings are incorporated here (Section~\ref{sec:method}). No human expert has read it. A Lean formalisation is in progress. Nothing in this version is machine-checked. The author would be grateful for reports of errors.

\end{document}